\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\NS}{\operatorname{NS}}

\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\cris}{\mathrm{cris}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Fil}{\operatorname{Fil}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\barf}{\overline{\F}_p}

\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\len}{\operatorname{length}}
\newcommand{\lat}{\mathcal H}

\title{Isogenies and automorphisms of K3 surfaces in positive characteristic}
\author{Christopher D. Long}
\date{1 January 2027}
\hypersetup{pdftitle={Isogenies and automorphisms of K3 surfaces in positive characteristic},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
We prove the lattice realization conjectures of Yang for K3 surfaces in positive characteristic. The construction uses the prime-norm case of Bragg and Yang's reflection theorem and a power of normalized relative Frobenius. At finite height we show that a polarizable integral algebraic isometry is induced by an isomorphism. The proof uses the integral lattices in the construction of CM lifts by Ito, Ito and Koshikawa. It gives a factorization of a prescribed isometry through a Frobenius twist and twisted derived equivalences. Over perfect fields we characterize descent by a condition on ample chambers. We answer a question of Matsumoto by proving that the transcendental characteristic polynomial of an automorphism at finite height is a power of one cyclotomic polynomial. A group action at finite height lifts precisely when its transcendental image is cyclic. We determine the least ramification index. Every single automorphism lifts. Simultaneous lifting can fail in precisely the characteristics $2,3,5,7,11$. A subgroup of index at most six always lifts, and the bound is sharp.
\end{abstract}

\section{Introduction}\label{intro}

Let $k$ be algebraically closed of characteristic $p>0$. Write $W=W(k)$ and $K=W[1/p]$. For a K3 surface $X/k$ put
\[
 \lat(X)=\prod_{\ell\ne p} H^2_{\et}(X,\Z_\ell(1))\ \times H^2_{\cris}(X/W).
\]
We use the cup products with the trace identifications. At $p$ the untwisted semilinear Frobenius is $F$. Write $\varphi=F/p$ for the normalized operator. Tensoring $\lat$ with $\Q$ gives the restricted product away from $p$ and the isocrystal at $p$.

An \emph{algebraic isometry} $g:X\rightsquigarrow Y$ means a map
$\lat(X)_\Q\to\lat(Y)_\Q$ induced by one rational algebraic correspondence of codimension two, preserving the pairings. Our arrows follow the action on cohomology. The transpose induces the inverse. An isogeny in the Chow sense of Bragg and Yang \cite[Definition~4.1]{by} also gives an isomorphism of rational Chow motives in degree two. We use their equivalence relation for maps, equality of all the displayed cohomological actions. A map is \emph{integral} if it carries the first full lattice onto the second, and \emph{polarizable} if it carries some ample rational class to an ample rational class. Thus an isomorphism $Y\to X$ acts in our direction by pullback.

\begin{theorem}[Lattice images]\label{exist}
Let $H\subset\lat(X)_\Q$ be a product of lattices equal to the given ones at almost all places. Assume that away from $p$ they are even self-dual and at $p$ the lattice is even self-dual with
\[
                p^2 H_p\subset F H_p\subset H_p,\qquad
                \dim_k (F H_p+pH_p)/pH_p=1 .
\]
There is a K3 surface $Y/k$ and a Chow isogeny from $Y$ to $X$ inducing the image $H$. One can use derived isogenies and one normalized relative Frobenius power, allowing inverse twists. A derived isogeny alone suffices exactly when the integral slope $<1$ lattice is unchanged.
\end{theorem}

This proves the existence assertions in \cite[Conjectures~6.7 and~6.8]{yang}, including the version with a prescribed quasi-polarization as explained in Section~\ref{pointed}. Yang works in odd characteristic and proves the supersingular case in \cite[Proposition~6.12]{yang}. Bragg and Yang \cite[Theorems~1.2 and~1.4]{by} give the derived criterion for $p\ge5$ and the unrestricted image statement over $\barf$ under Picard or degree hypotheses. Our proof for $p\ge5$ reduces the unrestricted assertion directly to their derived criterion. In the small characteristics we use their Proposition~6.2, whose statement has no lower bound on $p$. We explain the precise small-prime input below. At two, evenness means that the square lies in twice the coefficient ring. For crystalline evenness and the role of characteristic subspaces see \cite[pp.~326, 330--331]{og01}.

\begin{theorem}[Integral maps]\label{tor}
Let $X,Y$ have finite height. An algebraic isometry from $X$ to $Y$ is the pullback by an isomorphism $Y\to X$ if and only if it is integral and polarizable. The isomorphism is unique.
\end{theorem}

This proves the assertion proposed in \cite[Remark~6.6]{yang} and includes finite height at two. Bragg and Yang prove this for derived isogenies in characteristic at least five \cite[Theorem~1.5]{by}. Yang's later manuscript \cite[Theorem~3.5]{ynew} treats prime-to-$p$ derived maps with integral realizations, including finite height at two. For an earlier full faithfulness theorem using the canonical lift in the ordinary case over a finite field, see Taelman \cite[Theorem~B]{tae}. In the supersingular case for $p\ge3$ the analogous conclusion follows from crystalline Torelli \cite{og83,bl,yang}. We make no such assertion in the supersingular case at two.

\begin{corollary}\label{factor}
At finite height every algebraic isometry is induced by a Chow isogeny. It is induced by a derived isogeny if and only if it identifies the integral slope $<1$ lattices. In general one normalized relative Frobenius power before or after a derived isogeny suffices. Its signed exponent is uniquely determined by the given map.
\end{corollary}

The extra assertion here concerns a specified map. Realizing its image by a derived isogeny leaves an integral isometry between two different surfaces. Theorem~\ref{tor} controls precisely this last step.

Over a perfect field we also determine when the geometric realization descends. The full criterion involves the action on chambers in the new divisor lattice (Theorem~\ref{descend}). Two ordinary Kummer surfaces over $\F_5$ show why lattice stability alone is insufficient, even for an abstract Frobenius lattice at one prime. We compare the two different descent statements of \cite{yold,ynew} in Section~\ref{descent}.

For $\ell\ne p$ let $T_\ell(X)$ be the orthogonal complement of the geometric divisors in $H^2_{\et}(X,\Q_\ell(1))$. For a subgroup $A\subset\Aut(X)$ denote by $\bar A$ its image on this space. A lift of the action means a smooth projective model with the given action over a finite extension of $W$, with a chosen identification on the special fibre. We write $\phi$ for Euler's totient.

\begin{theorem}[Lifting automorphisms]\label{lift}
Let $X/k$ have finite height $h$ and let $A\subset\Aut(X)$ be any subgroup.
\begin{enumerate}
\item The image $\bar A$ is finite. The action lifts if and only if $\bar A$ is abelian, in which case $\bar A$ is cyclic. In particular any single automorphism lifts.
\item Suppose $\bar A$ is cyclic of order $n$. Write $n=p^a m$ with $p\nmid m$. The action lifts preserving the entire geometric Picard lattice over $W[\zeta_{p^a}]$. Any field of lifting contains a primitive $p^a$-th root of unity. The least ramification index is $\phi(p^a)$, and
\begin{equation}\label{div}
                    \phi(p^a)\ord_m(p)\mid h ,
              \qquad \ord_1(p)=1 .
\end{equation}
\item Every automorphism group here lifts simultaneously over $W$ if $p>11$. At each of $2,3,5,7,11$ there is a finite group on a finite-height K3 surface that does not lift simultaneously. The uniform single-automorphism ramification bound $10$ is attained.
\end{enumerate}
\end{theorem}

In odd characteristic Lieblich and Maulik \cite[Theorem~2.1, Corollary~4.2 and proof of Theorem~6.1]{lmka} give the finite-index lifting background, and Jang \cite[Propositions~3.5--3.7 and Theorem~3.9]{jangrep} proves finiteness and comparison results for the transcendental action. Jang's results on weakly tame actions \cite[Theorems~3.3 and~3.7]{jang} include Witt lifts in odd characteristic. The new issues are the wild action on the transcendental part, minimal ramification and simultaneous lifting. The construction of lifts from formal Brauer groups goes back to Nygaard and Ogus \cite{no}. See also \cite{inoue} for the approach by displays in odd characteristic. We use the all-prime construction of Ito, Ito and Koshikawa \cite{iik,iiks} in both Theorems~\ref{tor} and~\ref{lift}. Theorem~\ref{tor} is independent of the twisted-sheaf input to Theorem~\ref{exist}.

Matsumoto asks after \cite[Lemma~2.4]{matord} whether the transcendental characteristic polynomial can contain different cyclotomic factors at finite height. Corollary~\ref{single} answers this in the negative, independently of integral lifting. The argument extends the finite-field simplicity theorem of \cite{iiks} to arbitrary algebraically closed fields of positive characteristic. Theorem~\ref{index} gives sharp uniform indices for simultaneous lifting, for both arbitrary and normal subgroups. Section~\ref{orders} determines the possible wild parts of the transcendental orders of finite-order automorphisms. For comparison with results on the kernel of the action on the Picard group when the full automorphism group is finite see \cite[Proposition~6.1]{vla}.

\section{The lattice on the slope below one}\label{chain}

We first give a short proof of the unrestricted image assertion for $p\ge5$. In this section $H$ denotes the crystalline lattice only, in the isocrystal of a surface of finite height $h$. Its slopes are $1-1/h,1,1+1/h$ with multiplicities $h,22-2h,h$ \cite{og,lied,iik}. Use subscripts $-,0,+$ for these three rational spaces. The assertions apply to both the initial and target K3 crystals.

\begin{lemma}\label{chainlemma}
Let $J=H\cap H_{-,K}$ and $V=pF^{-1}$ on the negative part for the normalized slopes. The integral lattice $H$ is the orthogonal direct sum of the middle lattice and the hyperbolic pair consisting of $J$ and its dual. All the possible lattices $J$ in this fixed space form a single chain $V^jJ$, $j\in\Z$. Successive inclusions have colength one, and $V^hJ=pJ$.
\end{lemma}
\begin{proof}
Both $J$ and the projection $P$ of $H$ to this slope are $F$-stable. The rank of $F$ modulo $p$ on either is at most one, by saturation for $J$ and the quotient description for $P$. The determinant has valuation $h-1$. Thus the elementary divisors are $1,p,\ldots,p$. In particular $V$ preserves each of the two lattices and its image has colength one. Since $V$ has positive slope it acts nilpotently modulo $p$, so $V^hJ\subset pJ$ and equality follows from lengths.

Let $D$ be any full $V$-stable lattice. Take $j$ maximal with $D\subset V^jJ$ and choose $x\in D\setminus V^{j+1}J$. Its successive $V$-iterates generate each of the next $h$ one-dimensional quotients, since $V$ induces semilinear bijections between them. They span $V^jJ$ by Nakayama's lemma.

Now $FH\subset FJ+pH$ by equality of the two images modulo $p$. If $J\subsetneq P$, the chain gives $J\subset VP$, whence $FJ\subset pP$. Projecting the inclusion for $FH$ gives $FP\subset pP$, a contradiction. Thus the projector onto the negative part preserves $H$. Its adjoint is the positive projector and is integral by self-duality. The two summands are in perfect duality. On the middle summand $F$ is zero modulo $p$, and $\varphi$ acts bijectively by the determinant. This proves the claims.
\end{proof}

A full lattice stable under a bijective isometric semilinear $\varphi$ descends to its fixed $\Z_p$-lattice. Indeed a fixed basis modulo $p$ exists by Lang's theorem and lifts successively by the surjectivity of $t\mapsto t^p-t$. We will use this also on supersingular isocrystals.

\paragraph{Frobenius.}
For $r\ge0$ the pullback
\[
     p^{-r}(\Fr^r_{X/k})^*:\lat(X^{(p^r)})_\Q
                \longrightarrow\lat(X)_\Q
\]
is an isometry, since the degree is $p^{2r}$. It comes from an isomorphism of rational degree-two Chow motives. Both graph compositions equal degree times the diagonal by finite flatness and universal injectivity. Use a degree-one point and its image for the two outer projectors. Away from $p$ it is integral. Its crystalline image is $\varphi^r H$ for the initial lattice $H$, by the linearization of absolute Frobenius. In particular its image on $J$ is $V^{-r}J$. The inverse correspondence out of the appropriate inverse twist gives the same formula for negative $r$.

Consequently, at finite height one can first realize the precise required lattice at slopes $<1$ by a unique signed exponent. Transport the remaining problem to the Frobenius twist. For $p\ge5$ this proves Theorem~\ref{exist} by \cite[Theorem~1.2]{by}, since the latter theorem also handles the supersingular case. Indeed an even self-dual lattice at a tame prime in the prescribed rational space is isometric to the original one, as also follows by Lemma~\ref{move} below. Over $W$ the even self-dual lattices in question are hyperbolic by reduction and lifting hyperbolic pairs. This proof requires no good reduction theorem.

\section{Prime-norm changes of lattice}\label{moves}

Here is a direct method at every prime, replacing the strong approximation in \cite[\S6B]{by}. It also gives a bound on the number of moduli spaces required in finite height. Use $Q(x)=(x,x)/2$.

\begin{lemma}\label{move}
Let $H$ be an even self-dual lattice over $\Z_l$ or over $W$ with $l=p$. For $x\in H$ primitive with $Q(x)\in l^2R$, where $R$ is the coefficient ring, set
\[
   M=\{u\in H:(x,u)\in lR\},\qquad C=M+R x/l.
\]
Then $C=s_bH$ for a primitive $b\equiv x\bmod lH$ with $Q(b)=l$, where $s_b(v)=v-(b,v)b/Q(b)$.
\end{lemma}
\begin{proof}
Take $u\in H$ with $(x,u)=1$ and put $b=x+ltu$. Solve
\[
                    Q(x)/l+t+lt^2Q(u)=1
\]
by Hensel's lemma, starting at $t=1$ modulo $l$. Now $s_bM=M$, and $s_bu=u-(b,u)b/l$ belongs to $C$ since $u-(b,u)tu$ belongs to $M$. Thus $s_bH\subset C$. Both have the covolume of $H$, proving equality.
\end{proof}

For two distinct even self-dual lattices $H,H'$ take $a\ge1$ minimal with $l^aH'\subset H$. Choose $x\in l^aH'$ primitive in $H$. Then $H\cap H'\subset M$, and $x/l\in H'\setminus H$. Therefore replacing $H$ by $C$ decreases
\begin{equation}\label{dist}
                     d(H,H')=\len_R H'/(H\cap H')
\end{equation}
by exactly one. The decrease is at most one for any such move since $C/M$ has length one. This works at $l=2$ as well.

\paragraph{Geometric input.}
We recall the prime case of \cite[Propositions~2.7 and~6.2]{by}. Let the current lattice be marked by a K3 surface. At a single place $l$ choose $b$ as in Lemma~\ref{move}. At the crystalline place $l=p$ impose also
\begin{equation}\label{bf}
           y-\varphi y\in H+\varphi H,\qquad y=x/p.
\end{equation}
The result is unchanged on adding an integral vector to $y$. Complete $b$ at every other place to a primitive vector of half-square $l$, using $e+lf$ in a hyperbolic plane with $(e,f)=1$. Such a plane exists at the tame places by the K3 lattice, and in the full crystalline lattice by the lifting argument above. Evenness of the geometric lattice in characteristic two is used here \cite[p.~326]{og01}, \cite[Appendix~A.3]{bra}. Only the full crystalline lattice is used at an auxiliary place.

The resulting vector divided by $l$ is a mixed $B$-field. At $l=p$ this is precisely \eqref{bf}, and elsewhere the assertion is either integral or the usual tame Kummer identification. Its only possible nonzero primary component has prime order. Proposition~6.2 of \cite{by} gives a primitive derived isogeny with image $C$ at $l$ and unchanged image at every other place. In particular, the chosen vector need not come from a global divisor. The vector $(l,0,0)$ for the moduli construction becomes $(l,-b,1)$ on applying $\exp(-b/l)$, so is primitive even if the Brauer image of the Kummer class is zero. We return to the integral calculation in Section~\ref{small}. At each stage we pull back the next vector by the actual marking furnished by the previous isogenies. The local reflection specifies an image and need not act as the isogeny on individual vectors.

At finite height, after the shift of Section~\ref{chain}, the two lattices already agree on the two outer parts by duality. In the middle work over $\Z_p$ on the fixed lattices and choose the vectors over that ring. Then \eqref{bf} holds automatically. Together with the tame places this proves sufficiency, using exactly the sum of the distances \eqref{dist} at all tame places and in the fixed middle. This is minimal among sequences of single-place changes of the indicated kind after this shift.

\section{Supersingular lattices}\label{ss}

We give a local proof of connectivity in the supersingular case. The characteristic subspace description in odd characteristic is due to Ogus \cite[\S3]{og}. We include the argument with a quadratic form at two. No period map is needed here.

Let $H$ be any one of the even self-dual K3 crystals in the common slope-one isocrystal. Put
\[
       T=H^{\varphi=1},\qquad E=T\otimes_{\Z_p}W,\qquad
       L=\sum_{j\ge0}\varphi^jH.
\]
Then $L=E^\vee$ and $pL\subset E$. In fact $F^jH\subset p^{j-1}H$ for $j\ge1$. Given this for $j$, the integral operator $p^{1-j}F^j$ is topologically nilpotent and commutes with $F$. Its reduction therefore kills the one-dimensional image of $F$ modulo $p$. This proves the inclusion for $j+1$. Hence $L\subset p^{-1}H$. The inclusion $\varphi L\subset L$ is equality by the determinant. Its dual is the largest $\varphi$-stable sublattice of $H$, so is $E$ by fixed-vector descent. The same maximality gives $pL\subset E$.

Write
\[
 D=T^\vee/T,\qquad q(\bar y)=pQ(y)\bmod p,\qquad
 s=\len_W(H/E).
\]
The space $D$ over $\F_p$ is nonsingular of dimension $2s$, and $s\ge1$ since $\varphi H\ne H$. Indeed $pQ(L)\subset W$ by writing elements as sums from the even lattices $\varphi^jH$ and using $(L,L)\subset p^{-1}W$. This works also at two. Change by an element of $E$ leaves $q$ unchanged, and duality gives nondegeneracy of its polar form.

In $D_k=L/E$ let $B=H/E$. It is maximal totally singular. Its translates by $\varphi$ span $D_k$, and $B+\varphi B$ has dimension $s+1$ since $H$ and $\varphi H$ have distance one. Any rational vector in $B$ is orthogonal to all the translates of $B$, so is zero. Likewise for $\varphi B$. In particular
\begin{equation}\label{outside}
         0\ne d\in D,\quad q(d)=0
              \quad\Longrightarrow\quad d\notin B+\varphi B.
\end{equation}
Indeed after quotient by the intersection the sum is a hyperbolic plane, with just the two isotropic lines.

\paragraph{Moving a fixed vector.}
Suppose $y$ is fixed by $\varphi$, $Q(y)\in W$, $x=py\in T$ and $y\notin H+\varphi H$. The step of Lemma~\ref{move} to $C=M+Wy$ satisfies \eqref{bf}. Take $c\in H\cap\varphi H$ with $(x,c)=1$, possible since $(H\cap\varphi H)^\vee=H+\varphi H$. It follows that $M$ and $\varphi M$ have distance one. Indeed $M\cap\varphi M$ is one hyperplane condition on $H\cap\varphi H$, as $x$ is fixed. Adjoining $Wy$ to both gives $d(C,\varphi C)\le1$.

The fixed lattice in $C$ is
\begin{equation}\label{fixed}
                  T_C=(T\cap M)+\Z_p y .
\end{equation}
If $u+a y$ is fixed with $u\in M$, $a\in W$, then $(a-\sigma a)y\in H+\varphi H$, where $\sigma$ is Witt Frobenius. Thus $a\bmod p\in\F_p$. Subtract a $\Z_p$-multiple of $y$ and use $py\in M$. If $T_C$ has positive discriminant valuation, $C$ cannot be stable under $\varphi$ by descent. It follows that the distance is exactly one, so $C$ is again a K3 crystal by the elementary divisors of $p\varphi$.

The step can be reversed whenever $C$ is a K3 crystal. From $C$ use $x'=pc$, which is primitive since $c\notin C$. The common hyperplane is $M$ as $(pc,y)=1$, and $M+Wc=H$. Since $c\in\varphi H$ and $(x,c-\varphi c)=0$, we have $c-\varphi c\in\varphi M\subset C+\varphi C$. This verifies \eqref{bf} also in reverse.

\paragraph{Reduction to $s=1$.}
For $s\ge2$ a nonsingular quadratic space of dimension $2s$ over $\F_p$ has a nonzero isotropic vector $d$, by the finite-field zero bound for one quadratic equation. Lift it to $y\in T^\vee$. Then $Q(y)\in\Z_p$, $py\in T$ and \eqref{outside} gives the exclusion just used. In \eqref{fixed} we have $T\subset M$ and $T_C=T+\Z_p y$ has discriminant valuation $2s-2>0$. This reduces $s$ by one, and works for a prescribed abstract target as well as for the original crystal.

\paragraph{Joining two endpoints.}
Let $s=1$ for $H$ and $H'$, with fixed lattices $T$ and $T'$. The plane $D$ is anisotropic over $\F_p$, since its two geometric isotropic lines are $B$ and $\varphi B$. If $T\ne T'$, let $a\ge1$ be minimal with $p^aT'\subset T$, and take $x\in p^aT'$ primitive in $T$. Thus $y=x/p\in T'$ has integral half-square. It cannot be in $T^\vee$ by anisotropy, since $y\notin T$. Consequently $y\notin L=H+\varphi H$, and $x$ pairs to a unit with $T$. Formula~\eqref{fixed} replaces $T$ by another lattice of discriminant valuation two. The intersection with $T'$ strictly increases since $T\cap T'\subset M$ and $y\in T'$. Repeating gives $T=T'$.

Now $H$ and $H'$ are equal or correspond to the two isotropic lines of $D_k$. In the second case take $y\in H'$ generating $H'/E$ and $x=py$. It is primitive in $H$, with $Q(x)\in p^2 W$. The hyperplane $M$ is $E$ by the perfect pairing between the lines. Also $y-\varphi y\in L=H+\varphi H$, as required. The step gives $H'$.

Concatenate the reductions, the steps joining the endpoints and the reversed target reductions. Every time an isogeny is applied its starting lattice already has a geometric marking. All these steps are at $p$, and the tame places can then be treated independently. This completes the image construction.

\section{The derived condition and a chosen class}\label{pointed}

A primitive derived isogeny in \cite[Definition~4.2]{by} restricts on the transcendental Chow motive to the map induced by a twisted Fourier--Mukai equivalence. The algebraic part can be chosen separately by a rational isometry of divisor classes. A derived isogeny is a finite composition. For necessity in Theorem~\ref{exist}, the proof of \cite[Theorem~1.2]{by} uses \cite[Theorem~3.6 and Proposition~2.15]{by}. The integral twisted Mukai transform identifies the two slope $<1$ lattices, which are unchanged by twisting. The slopes $<1$ belong to the transcendental part. This proves necessity at every prime, using these inputs in their stated generality. It also follows from the restricted integrality argument of Section~\ref{small}. This finishes Theorem~\ref{exist}.

If a given quasi-polarization $\xi$ of $X$ belongs to $H$ at every place, its inverse image is a rational divisor on $Y$ by the transpose correspondence. This divisor is integral. Indeed $\Pic(Y)$ is torsion-free and primitivity of an individual class is detected prime by prime. Away from $p$ use the Kummer sequence, and at $p$ use the injection
\[
      \Pic(Y)/p\ \lhook\joinrel\longrightarrow\
      H^2_{\mathrm{fl}}(Y,\mu_p)\ \lhook\joinrel\longrightarrow\
      H^2_{\mathrm{dR}}(Y/k)
\]
of \cite[Proposition~6.1]{br}, compatible with reduction of the crystalline first Chern class. This is an injection of $\F_p$-spaces. We need no assertion about injectivity after extending the source to a $k$-space. The inverse class has positive square. A change of sign and reflections in smooth rational curves on $Y$ make it big and nef \cite[Lemma~6.2]{yang}. The argument works at two as well. Choose the sign for positive degree against an ample class and minimize this positive degree among the reflections. A negatively intersecting irreducible curve would have negative square by the positive cone inequality, hence would be a smooth rational curve of square $-2$ by adjunction. Its reflection preserves the positive component and lowers the degree. These corrections are integral derived isometries, using divisor products for the reflections and the shift for the sign. Composing on the source gives exactly the prescribed pointed image. The same argument detects primitivity in the new lattice if required.

\section{The integral calculation at a small prime}\label{small}

The geometric input above is a published proposition. Since the proof of \cite[Theorem~3.6]{by} leaves details of a lifting argument for small primes implicit, we record a check of the part of integrality used here. We retain the moduli space, its universal twisted equivalence and the rational Mukai transform from \cite[\S3 and proof of Proposition~6.2]{by}. Our check works even when the moving prime is the characteristic. It uses the mixed component of the second Chern class and avoids any assertion of integral Riemann--Roch in dimension four.

First, for $l=p$, the criterion \eqref{bf} has the following interpretation. We have $b-\varphi b\in pH+FH$. Hence $\varphi b\in H$ and $b\in\varphi H$, using $p^2H\subset FH$. Modulo $p$ the class of $b$ lies in the common first steps of the Hodge and conjugate filtrations. Under inverse Cartier the Hodge grade-one class maps to the class of $\varphi b$ in conjugate grade one, which agrees with the image of $b$ there since the difference lies in the image of $F$ modulo $p$. This is precisely the logarithmic condition for the Kummer lift. Compare \cite[Theorem~3.4.10 and Lemma~3.4.11]{bl}, \cite[(6.0.3) and Proposition~6.1]{br} and the all-prime statement \cite[Proposition~2.7]{by}. The calculation makes no division by two.

\paragraph{One component of the transform.}
Write $n=l$. Use the universal kernel on $Y\times X$ with its inverse given by the shifted dual, and let $e_0=(1,0,0)$ and $e_4=(0,0,1)$ in Mukai coordinates. Use a Kummer lift for the source twist defined by the determinant of the inverse point transform. Indeed this complex has rank $n$, so its determinant on the source multiplicative gerbe is an invertible sheaf of weight $n$. This both kills the source Brauer class by $n$ and gives the normalization of \cite[(29)]{by} with vanishing twisted first Chern class for that point transform. On $X$ use the original Kummer lift. Isotropy of the two point transforms then gives
\[
 \Phi(e_4)=n e_0,\qquad \Phi^{-1}(e_4)=n e_0,\qquad
 \Phi(0,z,0)=(0,Gz,0)
\]
for the rational isometry $\Phi$, with $G$ its degree-two part. Write $B=b/n,\ B'=b'/n$ for the chosen lifts, using integral components at the other primes.

The degree-two to degree-two block of
$\Psi=\exp(-B)\Phi\exp(B')$ is integral. To see this, use Brauer--Severi splittings $f:P\to X$ and $f':P'\to Y$ with the two tautological lines on the corresponding gerbes, as in \cite[Appendix~A.3]{bra}. On $P$,
\[
                       f^*B=c_1(\OO_P(n))/n+u
\]
with $u$ integral by reduction of the Kummer class, and likewise over $Y$. Here $\OO_P(n)$ denotes the descent of the $n$-th power of the tautological line in this convention. Pullback is saturated in degrees two and four. Indeed relative cohomology is that of projective space with trivial descent on each even rank-one piece. The hyperplane classes on local trivializations are invariant in relative cohomology. The Leray sequence degenerates by parity with free graded pieces, giving saturation also for the product. For the crystalline calculation use the relative projective bundle calculation \'etale locally as in \cite[Proposition~A.3.1]{bra}.

After cancelling the two tautological lines on the product, the pulled-back kernel class of $\Psi$ is an ordinary Chern character multiplied by $\exp(u'-u)$ and the Todd square roots pulled up from the two surfaces. The only component needed has degree two on each factor. The Todd classes contribute just their constants there. The first class of the ordinary complex has the form $c'+c$ from the two factors since first cohomology vanishes. Thus the contribution of its square divided by two is $c'c$, integral even at two. The same calculation applies to the exponential. The ordinary second class is integral. This proves the assertion by saturation.

The numerator $b'$ is primitive at $n$. Otherwise its Kummer lift is zero, by the tame comparison or logarithmic injectivity. With a compatible trivialization the ideal sheaf of a point gives the class $e_0$, whose transform would be $e_4/n$. But a twisted complex of rank and first class zero has integral top class here. On the splitting this follows from the negative of the ordinary second Chern class since the two lower components vanish. Saturation descends the conclusion.

For integral $z$ write
\[
 \Psi(0,z,0)=(r,A,t),\qquad
 r=(b',z),\qquad A=Gz-rB,\qquad t=-(B,Gz)+r/n .
\]
Away from $n$ the integrality of $A$ suffices. At $n$ choose $z_0$ with $r_0=1$ by unimodularity. Preservation of the Mukai form gives $t_0=Q(A_0)-Q(z_0)$, which is integral. Pairing with the image of $z_0$ now gives the integrality of $t$ for every $z$. Hence
\[
                              s_b Gz=A+t b
\]
is integral, and the inclusion of lattices is equality by self-duality. This proves the image formula. The two rational kernels show that $G$ identifies the rational divisor spaces. Taking this restriction for the algebraic summand in the construction before \cite[Definition~4.2]{by} gives a Chow isogeny with exactly this degree-two action.

\paragraph{The rational Chow maps.}
We spell out the compatibility used here with flat gerbes. The twisted characters in \cite[\S3]{by} are multiplicative, as can be checked on Brauer--Severi splittings by cancelling the tautological lines. Pullback is injective in rational Chow, by the projection formula with a suitable power of a relative ample class. In the convolution of two kernels the opposite weights on the middle factor cancel. To apply Riemann--Roch to the resulting pushforward, tensor by the pullback of an opposite-weight locally free sheaf on the target product. Such a sheaf is obtained from the two Brauer--Severi presentations. Apply ordinary Grothendieck--Riemann--Roch \cite[\S15.2]{fulton} and cancel its twisted character by the projection formula, possible since the rank is nonzero. For the identity kernel the diagonal formula with cancelling twists gives Mukai class the diagonal. Thus the total rational Mukai classes of inverse kernels compose to the diagonal.

After projection to the transcendental motives on the outside, only bidegrees of correspondences of codimensions $(2,2)$ in this composition can contribute in codimension two. A term of codimension zero or one is killed by the adjacent projector, since divisors on the product split into pullbacks by vanishing of $\Pic^0$. Between the two codimension-two terms we can insert the intermediate transcendental projector. The omitted projectors are sums of exterior products of complementary codimensions. Composing through them still gives exterior products of those codimensions, killed on at least one side by the outer projectors. This gives the inverse maps on transcendental Chow motives.

\paragraph{Low slopes.}
For the necessity assertion at finite height, take an arbitrary twisted equivalence. At $p$ one can use crystalline $B$-fields fixed by $\varphi$ \cite[Proposition~2.6]{by}. To check denominators in the mixed component calculation, on either side use the actual Kummer normalization of the kernel. Write its exponent as $N=p^a m$, $p\nmid m$, and carry the class to a $\mu_{p^a}$-class by $\zeta\mapsto\zeta^m$. If $b$ lifts the logarithm of this last class modulo $p^a$, use $B=b/(mp^a)$, or zero if $a=0$. On a splitting where the original class is the $N$-th root class of a line bundle $L$, its image is the $p^a$-th root class of the same $L$. Thus $f^*B-c_1(L)/N$ is integral. The adjustment making $B$ fixed by $\varphi$ is integral. The exponential of a fixed $B$ acts identically on the slope $<1$ part of untwisted degree two. In the Mukai crystal the outer degrees have slope one. Thus the integral mixed block restricts to the original map on the low slope lattice. Applying this also to the inverse proves equality. Changing the auxiliary lifts by divisor classes does not affect this restriction.

\section{The transcendental motive and cyclotomic factors}\label{simple}

There is a way to answer the question after \cite[Lemma~2.4]{matord} without using either of our lifting constructions. It gives a useful strengthening of the specialization argument. Here all correspondences have rational coefficients. Write $D_X$ for the algebra of endomorphisms of the transcendental numerical motive with twist one. One obtains its projector by removing a point, its transpose and the divisor projector given by the inverse Picard pairing. The algebra acts faithfully on $T_\ell(X)$ by \cite[Corollary~1.4]{iiks}.

\begin{proposition}\label{division}
If $X$ has finite height over $k$, then $D_X$ is a division algebra.
\end{proposition}

\begin{proof}
For $k=\barf$ this follows from \cite[Theorem~2.8]{iiks}, since any one correspondence and the geometric divisor basis are defined over a sufficiently large finite field. In general suppose a nonzero $u\in D_X$ has both nonzero kernel and nonzero image on $T_\ell(X)$. Spread the surface, a representative correspondence and a basis of the geometric Picard group over a smooth integral variety $S$ over a finite field. Shrink to keep finite height everywhere. We may assume positive base dimension by the case already proved. The geometric generic transcendental space gives a lisse sheaf on $S$, the perpendicular to the spread divisor basis. The action of $u$ is a lisse endomorphism. Denote its nonzero kernel and image sheaves by $V_1,V_2$.

Pass to a connected finite \'etale cover so that the algebraic monodromy group on the external direct sum $V_1\oplus V_2$ is connected. Neither $V_i$ has a nonzero invariant vector, even after this passage, by the Tate theorem for divisors over the finitely generated function field \cite[Theorem~1]{mp}, \cite[Theorem~A.1]{kmp2}, \cite{err}. Indeed each lies in the orthogonal complement of all geometric divisors.

Choose a positive integer $N$ divisible by the orders of all roots of unity of degree at most $22$ over $\Q_\ell$. There are only finitely many by the unramified degree for prime-to-$\ell$ roots and the ramification degree for $\ell$-power roots. On each $V_i$ the condition that the $N$-th power be unipotent cuts out a proper closed subset of the connected algebraic monodromy group. Otherwise every characteristic polynomial on $V_i$ would be constant by connectedness and equal to the polynomial at the identity. A group of unipotent matrices has a common nonzero fixed vector, also over $\Q_\ell$ by scalar extension for invariants. The union of the two proper closed subsets is still proper. By Chebotarev \cite[Theorem~B.9]{pink} there is a closed point outside this union, in the sense that its Frobenius avoids both subsets. Here we use the density of Frobenius conjugacy classes in the fundamental group, obtained by applying that theorem to each finite quotient.

At this point the transported generic transcendental space is the orthogonal sum of the special transcendental space and a space of additional divisor classes. The correspondence and its transpose preserve the special divisor space and hence preserve this splitting. On the special transcendental space $u$ acts either invertibly or by zero by the finite-field result. Accordingly its kernel or its image on the transported space consists entirely of divisor classes. The eigenvalues of Frobenius there are roots of unity since we have twisted by one. This contradicts the choice of the point.

Thus nonzero elements act invertibly. The algebra is finite dimensional by \cite[Corollary~1.4]{iiks}, so injectivity of multiplication by such an element implies its invertibility in $D_X$.
\end{proof}

\begin{corollary}\label{single}
For an automorphism $\gamma$ of a finite-height K3 surface the characteristic polynomial on the transcendental part, tame or crystalline, is a power of a single cyclotomic polynomial $\Phi_n$. The order on this part remains $n$ at every finite-height specialization of the pair.
\end{corollary}

\begin{proof}
First work over $\barf$. The transcendental action is unitary for the transpose, hence lies in a compact real group by \cite[Lemma~3.5 and Corollary~3.6]{iiks}. Equivalently, its powers are bounded in the real algebra, so all complex roots of its minimal polynomial have modulus one. The characteristic polynomial is rational and the same in all realizations. Indeed the traces of positive powers on full degree two are the intersection numbers of the graphs with the diagonal minus two, and the divisor traces agree. Its coefficients are integral at every prime, using the full integral lattices and dividing by the monic integral divisor polynomial. Kronecker's theorem now gives roots of unity. Since the action belongs to a division algebra, its minimal polynomial over $\Q$ is irreducible and thus cyclotomic.

For general $k$ the action again has irreducible minimal polynomial over $\Q$ by Proposition~\ref{division}. At a finite-field specialization as in that proof the nonzero special transcendental space is stable under the transported action. Its minimal polynomial divides the generic one, hence they agree. This proves the assertion for tame cohomology. The same trace calculation works on crystalline cohomology over $k$. The action there has finite order as well. To see that no unipotent part occurs, spread $\gamma$ as above. Project $\gamma^n-1$ on both sides by the spread transcendental projector. Its entire tame action vanishes at every closed point by lisse transport, so its entire crystalline action vanishes there by \cite[Corollary~2.2]{iiks}. The crystalline vanishing test in Section~\ref{spread} then gives vanishing at the generic point. Finally for any finite-height specialization the same argument with the nonzero stable subspace on tame cohomology gives the same order.
\end{proof}

\section{Integral lattices on lifts of finite height}\label{int}

In this section and Section~\ref{prescribe} take $k=\barf$. All special data are defined over a sufficiently large finite field $\F_q$. We enlarge this field freely. We use finite extensions of $K=W(\barf)[1/p]$ and a single isomorphism of algebraically closed fields $\overline K\simeq\C$, possible by transcendence degree. On second cohomology use the Tate twist one throughout these sections. Thus the three slopes are $-1/h,0,1/h$.

\paragraph{Numerical endomorphisms.}
Use $D_X$ as in Section~\ref{simple}. Denote by $*$ the transpose. We use
\cite[Corollary~2.2, Propositions~2.4 and~2.7, Theorem~2.8, Corollaries~2.9 and~3.6]{iiks}. On the square, numerical equivalence agrees with the homological equivalences for all our realizations. The algebra $D_X$ is a division algebra with positive involution. Its centre is the CM field generated by normalized Frobenius after sufficient extension. Each maximal subfield $N$ stable under $*$ is CM with conjugation $*$ and has degree $22-\rho(X)$ over $\Q$, where $\rho$ is the geometric Picard number.

Such a field exists, including one containing any given unitary element $b\in D_X$. Start with the centre and $b$ and take a maximal commutative $*$-stable subfield containing both. If its centralizer were larger, it would contain a self-adjoint element outside the field. Indeed take the symmetric and skew parts of any element outside, and multiply the skew part by a nonzero central skew element. Adjoining the self-adjoint element gives a field by the division property, a contradiction. The double centralizer formula gives maximality. A primitive generator of $N$ can be taken unitary. Choose $t\in N$ with the values of $t/\bar t$ pairwise distinct under the embeddings, by avoiding finitely many proper algebraic subsets.

\paragraph{The lift used below.}
We detail the integral information we need from \cite{iik}. Start with a primitive ample class and the Kuga--Satake point with additional structures of \cite[\S6.2]{iik}. Finite height ensures that this is in the smooth locus \cite[Corollary~6.18]{br}. Use \cite[Proposition~5.2 and Remarks~6.9--6.10]{iik} for the period map, including the correction at two \cite{err}. Write $G_0$ for the one-dimensional formal Brauer group. Let $G$ be a lift of this formal group over the integers of a finite totally ramified extension of $W(\F_q)[1/p]$. We pass to the compositum with $K$, with valuation ring $R$. The construction of \cite[Theorem~7.1 and proof of Theorem~9.7]{iik} gives a projective lift $\mathcal X/R$. In this construction the choice of $G$ precedes any condition of complex multiplication.

\begin{lemma}\label{splitgeneric}
For the lift made in this way there is an integral Galois-stable decomposition
\[
      H^2_{\et}(\mathcal X_{\overline K},\Z_p(1))
                          = U^-\oplus U^0\oplus U^+ .
\]
Here $U^+=(T_pG)^\vee$, $U^-$ is its perfect dual, and $U^0$ is unramified. The sum of the outer two is orthogonal to the middle. The three lattices map by $M_{\cris}$ of \cite[\S3]{iik} to the three integral slope summands of $X$ in the indicated order. The positive part, with its rational filtration, is the contravariant Dieudonn\'e module of $G_0$ with the filtration from $G$. The line $\Fil^1$ is on this part. On the middle part the integral comparison is scalar extension from $U^0$.
\end{lemma}

\begin{proof}
The statement is about the specific construction. The rational filtration alone would not in general determine an integral lattice over a ramified trait.

Use the self-dual enlargement $\widetilde L$ of \cite[\S4]{iik} with auxiliary lattice $\Lambda_0$. The primitive K3 lattice is the orthogonal complement to $\Lambda_0$ in the enlarged vector representation, up to the sign convention on the form. The same identification holds on the crystalline side by \cite[Propositions~6.4--6.6]{iik}. On that side the outer summands form a perfect pair and the auxiliary lattice lies in the middle. The integral vector representation constructed in \cite[\S7.2 and Lemma~7.3]{iik} is
\begin{equation}\label{vec}
      (T_pG^*)^\vee(1)\ \oplus\ (T_pD)^\vee\
                      \oplus\ (T_pG)^\vee,
\end{equation}
where $G^*$ is the Cartier dual and $D$ is \'etale. The inclusion of $\Lambda_0$ is in the middle. The comparison of this lattice respects these markings. At two we use the integral $M_{\cris}$ result of \cite[\S\S3.3 and 11.4]{iik}, including the distinction there between this result and the period map over $A_{\cris}$.

We explain why \eqref{vec} is the vector lattice on the actual lift. By \cite[Proposition~7.7, Corollary~7.8 and \S7.4]{iik}, the spin lattice constructed from \eqref{vec} is realized by the $p$-divisible group on the lifted Shimura point, as a marked deformation of the special one. The marking matters here. The deformation is taken in the universal deformation space of the special $p$-divisible group, using the quotient in \cite[Lemma~3.8 and proof of Proposition~4.6]{kmp2}. As in \cite[\S7.4]{iik} the special object is defined over a finite field. One can make the finite-field test of \cite[(3.8.1)]{kmp2} separately at every truncation. The point of the universal deformation ring modulo a power of the uniformizer is defined over a finite residue extension. The rational tensors in the test are unique, their integrality descends by faithful flatness, and a trivialization of the torsor of tensor-compatible isomorphisms is available after a finite residue extension by smoothness and Hensel lifting. The filtration cocharacter modulo that power is finite data as well. This gives factorization through the quotient to every order, hence on the complete trait. This argument does not require a single finite field of definition for all the truncations. In the endomorphism lattice of this spin module there are now two vector lattices, the constructed one and the one obtained from the Shimura point. Their rational crystalline images are the same by the diagram in \cite[Proposition~7.7(4)]{iik} and the independence of the enlarged crystalline tensors in \cite[\S4.6]{iik}. Thus the rational subspaces agree by crystalline comparison in these endomorphisms. Both inclusions are saturated by the integral Clifford models in \cite[\S4.5 and Proposition~7.7(1)]{iik}. In fact, evaluating left multiplication at $1$ recovers the vector in the degree-one span of the ordered Clifford basis, a direct summand over $\Z_p$. This argument does not divide by a trace factor. The form is recovered from the Clifford relation. The marking of $\Lambda_0$ agrees by the lifting of special endomorphisms in \cite[\S7.4]{iik}.

The outer pair in \eqref{vec} is therefore a unimodular summand inside the primitive lattice on the generic K3 surface. It splits off from the full lattice by orthogonal projection using its own perfect pairing. This avoids splitting off the polarization integrally. Its orthogonal complement is rationally unramified, since one adds just the polarization line to the unramified primitive middle. It is then integrally unramified. Over our strictly henselian trait this is the trivial representation.

By additivity of $M_{\cris}$ and \cite[Theorem~3.2(2)]{iik} we have a direct sum of lattices in the full special crystal. Each is the intersection with its rational slope part, so is the required lattice. Finally the integral comparison for the $p$-divisible group identifies the positive lattice with the indicated Dieudonn\'e module and the filtration follows from \cite[Lemma~7.3 and Proposition~7.7]{iik}. This proves all assertions.
\end{proof}

\begin{corollary}\label{pic}
The lift of Lemma~\ref{splitgeneric} preserves the whole geometric Picard group, and every special divisor lifts over $R$.
\end{corollary}
\begin{proof}
The crystalline class of a divisor is fixed by $\varphi$, so belongs to the middle part, of filtration degree zero after the twist. The $p$-adic Lefschetz theorem of Berthelot and Ogus \cite[Theorem~4.24]{mapo} gives a lift of a positive multiple. Use formal GAGA for the projective family. This gives a rational inverse to specialization.

The rational inverse class is integral in every tame realization by smooth proper base change. At $p$ its Chern class is in the rational middle part, since the crystalline realization of the inverse class lies there and crystalline comparison is faithful. On this part the comparison is scalar extension from the integral lattice by Lemma~\ref{splitgeneric}. Thus the inverse class is $p$-integral as well. The complex Lefschetz theorem on $(1,1)$-classes now gives an integral geometric class. It is Galois invariant by injectivity of specialization. The lift has a section by smoothness over the strictly henselian trait, so there is no Brauer obstruction to descent of this line bundle. Taking a divisor closure on the regular total space extends it. Specialization is injective by smooth proper comparison and torsion-freeness of the Picard groups.
\end{proof}

\paragraph{Subfields on CM lifts.}
For a $*$-stable maximal subfield $N\subset D_X$, choose the particular CM lift in \cite[Theorem~3.10]{iiks}. We describe the choices because a rational CM lifting statement by itself would not suffice. In the notation of \cite[Theorem~3.4]{iiks} we have, on rational points, a surjection
\[
       I^{\rm KS}(\Q)\longrightarrow I(p(X))(\Q)
\]
with scalar kernel. Here $I^{\rm KS}$ is Kisin's group of Kuga--Satake quasi-endomorphisms with the indicated structures and $I(p(X))$ is the connected isometry group of the primitive numerical motive. We have taken a sufficiently large finite field. Take a unitary generator of $N$, acting trivially on primitive divisors. On the transcendental space the isometry has determinant one. Indeed Frobenius has paired reciprocal eigenvalues and neither $1$ nor $-1$ occurs, so commuting isometries act by dual maps on the paired eigenspaces. This puts the primitive isometry in the indicated group. Lift it through this surjection and put the lift into a maximal torus. The construction of \cite[Theorem~9.7]{iik} uses Lemma~\ref{splitgeneric} with $G$ as in the proof of \cite[Lemma~9.6]{iik}. In particular the full ring of integers of some degree-$h$ field $L'/\Q_p$ acts on $G$. This last assertion uses the choice of a maximal commutative subfield in the local division algebra and the construction with formal modules in that proof.

The Betti transcendental space of the CM lift is a line over $N$ and specialization identifies its endomorphism field with the specified subfield. Mark it by this identification. These are Hodge endomorphisms represented by algebraic cycles by \cite[Theorem~1.1 and corollary on p.~3]{bus}. All specializations here act by their prescribed maps in every realization, by \cite[Corollary~2.2]{iiks}, smooth proper base change and comparison compatible with correspondences \cite[\S11]{iik}. The identification $\overline K\simeq\C$ lets us define any finite collection of the cycles over a finite extension.

\begin{lemma}\label{field}
There is exactly one place of $N$ corresponding to the positive slope. Its completion $L$ has degree $h$ over $\Q_p$. Under the marked action, $U^+$ is a free rank-one $\OO_L$-module. The residue embedding of $L$ specified by $\Fil^1$ is determined by the positive integral crystal with its $N$-action.
\end{lemma}

\begin{proof}
The positive isocrystal of dimension $h$ and slope $1/h$ is simple, with endomorphism division algebra of degree $h$ over $\Q_p$. Thus exactly one idempotent of the product $N\otimes\Q_p$ acts there as the identity. This component accounts for the entire place. Indeed normalized Frobenius over the chosen finite field is in $N$ and its conjugates at any one place have the same valuation. The action of this endomorphism on the special crystal is the linear extension of the indicated power of normalized Frobenius from the finite field. Its valuations distinguish the slope spaces. Since the generic transcendental space is a line over $N$, comparison gives the degree assertion, and the generic summand $U^+[1/p]$ is an $L$-line. In these comparisons all actions may be made Galois equivariant after finite extension.

Consider the subalgebra of the division algebra preserving $\Fil^1$ after extension of scalars to the field of lifting. It injects by restriction into the scalar field of this line, since every nonzero endomorphism is invertible. It is therefore a field of degree at most $h$ over $\Q_p$. It contains $L$ by the marked CM action. It also contains $L'$ from the lifted formal group in Lemma~\ref{splitgeneric}. Hence the two are equal as embedded fields. Full faithfulness of crystalline comparison gives the same equality on the generic representation. In particular $\OO_L$ acts on the integral $U^+$, which is therefore free of rank one over it.

The action on the Hodge line of $G$ reduces on $\OO_L$ to the action on the invariant differentials of $G_0$. This line is the kernel of Frobenius modulo $p$ in its contravariant Dieudonn\'e module. Equivalently, an integral isomorphism of two such Dieudonn\'e modules intertwining $L$ induces an isomorphism of their special formal groups with the full order action, by Dieudonn\'e theory. This proves the last assertion.
\end{proof}

\section{Prescribing the isometry on the lift}\label{prescribe}

Let $g$ be the given integral algebraic isometry for Theorem~\ref{tor} over $\barf$. It identifies the rational divisor spaces by its algebraic action and the transpose. Its transcendental part $g_T$ identifies $D_X$ with $D_Y$ by conjugation, preserving the involutions. This makes sense in the numerical category since its inverse there is its transpose. Choose a $*$-stable maximal subfield $N\subset D_X$ and transport it by $g_T$. Use the two CM lifts just described with these markings.

\begin{lemma}\label{align}
The two marked lifts can be chosen with identical embeddings of $N$ on their holomorphic two-forms, without changing any special-fibre marking.
\end{lemma}

\begin{proof}
The positive place is the same by $g_T$ and the corresponding residue embeddings agree by Lemma~\ref{field}, using integrality on the positive lattice. The embeddings of $L$ on the two lifted lines therefore agree on the maximal unramified subfield. They are conjugate over $K$. Indeed an Eisenstein polynomial for a uniformizer remains Eisenstein over $W$. Conjugate one entire lift, including all its markings, by such an automorphism of $\overline K/K$. It induces the identity on the residue field. Use the common isomorphism to $\C$ on both sides. The de Rham and Betti Hodge lines then have the asserted embeddings.
\end{proof}

\begin{proposition}\label{prescribed}
On these lifts there exists an integral Hodge isometry whose specialization agrees with $g$ in all rational realizations.
\end{proposition}

\begin{proof}
Choose bases of the two transcendental $N$-lines. Put $N_0=N^+$. Their forms have the shape
\[
                (x,y)\longmapsto\Tr_{N/\Q}(a_i x\bar y),
          \qquad a_i\in N_0^\times,\qquad i=X,Y ,
\]
by the adjoint relation. The ratio $a_X/a_Y$ is totally positive by the Hodge--Riemann signs and Lemma~\ref{align}. Away from $p$ it is a local norm from $N$ at every place of $N_0$, by the $N$-linear isometry $g_T$ and smooth proper base change. Above $p$ the positive and negative places form a split conjugate pair. At the other places use the middle summand of Lemma~\ref{splitgeneric} on both lifts. On rational spaces the $\varphi$-fixed part identifies with the generic middle representation, including the form and the $N$-action on its transcendental subspace. The given $g_T$ induces an isometry of these fixed parts. This gives the norm condition also at $p$.

By the cyclic norm theorem \cite[Chapter~VIII, Theorem~3.1]{cft} there is a multiplier $b\in N^\times$ with $b\bar b=a_X/a_Y$. Equivalently apply the quadratic Hasse principle to the norm equation. Multiplication by $b$ is a rational Hodge isometry on the transcendental parts, since the Hodge embeddings agree. Extend it using the given rational divisor action. This Hodge isometry is algebraic by Buskin \cite{bus}.

Write $g'_T$ for the specialized transcendental map of this first isometry. It intertwines the two $N$-actions, but we must still prescribe the map. The element
\[
                              u={}^{t}g'_T g_T\in D_X
\]
is unitary and commutes with $N$. It therefore belongs to $N$ by maximality. Multiplication by $u$ lifts on the very same $N$-line. Precompose by this Hodge isometry, extended by the identity on divisors. The resulting rational Hodge isometry $f$ specializes to $g$ in every realization. Here the assertion about numerical classes determining cohomological actions is used on a square only, for the element $u$. We have used no Tate assertion for the mixed product.

By base change $f$ is integral away from $p$. For $p$ use a common finite extension over which the correspondences are defined. After extension apply \cite[Theorem~3.2(2)]{iik} again to the two full lattices, then intersect with the rational slope summands as in Lemma~\ref{splitgeneric}. The $p$-adic map respects the three rational summands, as can be checked after crystalline comparison by the distinct slopes. On $U^+$ write it as
\[
                        f_p^+=\pi_L^s v,\qquad s\in\Z ,
\]
where $\pi_L$ is a uniformizer of $L$ and $v$ is an isomorphism of the two $\OO_L$-lattices of Lemma~\ref{field}. Both factors are equivariant after finite extension. Functoriality makes $M_{\cris}(v)$ an integral isomorphism. On the rational crystalline image multiplication by $\pi_L$ has determinant of valuation $[\kappa_L:\F_p]>0$ by comparison on determinants, with $\kappa_L$ the residue field. The determinant of $g$ on the positive parts has valuation zero by the integral hypothesis. Thus $s=0$. Perfect duality gives the assertion on $U^-$ and scalar extension gives it on $U^0$. This proves integrality at $p$, hence over $\Z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tor} over $\barf$]
Lift a pair of matching ample classes, clearing denominators, by Corollary~\ref{pic}. These lifts are ample by openness and match under $f$. Integral Torelli over $\C$ \cite[Theorem~7.5.3]{huy} gives an isomorphism inducing $f$. It is defined over a finite extension of the field of the lifts, using the common isomorphism $\overline K\simeq\C$. The isomorphism extends across the special fibre by Matsusaka--Mumford \cite[Theorem~2 and Corollary~1]{mm}, since the special K3 surfaces are nonruled and the polarizations match. Its special map gives precisely $g$. Uniqueness follows from faithfulness on one tame second cohomology \cite[Theorem~1.4]{keum}.
\end{proof}

In this last step the existence of an isomorphism over an algebraic closure suffices. When the two projective families and matching polarizations have already been chosen over a strict complete trait, the isomorphism descends over that trait if its special map is prescribed. Indeed the extension over a finite normal extension and all its Galois conjugates agree on the special fibre. They then agree on generic tame cohomology by base change and hence as maps by Torelli. Descent on the generic fibre followed by the same extension theorem over the original trait gives the assertion.

\section{Spreading and factorization}\label{spread}

\begin{proof}[Completion of the proof of Theorem~\ref{tor}]
Spread the pair, the correspondence and two matching ample line bundles over a smooth integral affine base $S$ of finite type over a finite field. Clear the denominators of the ample classes simultaneously. We may take a flat spread of every component of the cycle, with all fibres of finite height by openness. The action and the pairing in each tame realization are maps of lisse sheaves, after inverting the denominators of the correspondence where necessary. Integrality of a rational lisse map between lisse lattices can be tested at one geometric point. All tame conditions therefore hold throughout this one spread.

For the crystalline assertion, shrink $S$ and choose a smooth $p$-adic lift with ring $B$, using \'etale coordinates. The relative crystalline modules in degree two on this frame are finite locally free and commute with base change. See \cite[Chapter~7]{bo} and the K3 application in \cite[\S2, p.~11]{laz}. The rational correspondence gives matrices over $B[1/p]$ compatible with evaluation at every lifted point. To spell this out, resolve the structure sheaf of each flat cycle by vector bundles on the smooth relative product, using its projectivity over an affine. Its second Chern character restricts to the class of the cycle on every fibre, by the leading term formula \cite[\S18.3]{fulton}. Use the relative crystalline Chern classes, K\"unneth and the cup pairing. One can construct the classes by the projective bundle formula on the frame and normalize the top trace by the square of a relative ample class divided by its degree. These procedures commute with evaluation.

Take a lift $B\to W(k)$ of the geometric generic point by formal smoothness. This map is injective modulo $p^n$ for every $n$, by induction from injectivity modulo $p$ and flatness. Consequently any matrix integral at this point is integral on the frame. Apply this to both the given map and its transpose. The rational isometry identities also persist, so all crystalline conditions hold at every geometric closed point. Conversely a rational matrix vanishing at all these closed points vanishes identically. Clear denominators and reduce modulo $p$. By density and reducedness the result is zero. Divide by $p$ and repeat.

Use the relative scheme of isomorphisms matching the two ample line bundles. It has finite type, by the fixed Hilbert polynomial of their graphs in the product polarization. Matching the given action at one tame prime is constant on each connected component. The union of matching components meets every geometric closed fibre by the result over $\barf$. Hence some such component dominates $S$. On a smooth reduced open in a dominating irreducible component the graph agrees with the given correspondence in all realizations at every closed point, by uniqueness at the chosen prime. The lisse argument and the preceding crystalline vanishing test give equality at the geometric generic point. The polarized isomorphism scheme has zero-dimensional fibres by rigidity of K3 automorphisms, so this gives the desired isomorphism over $k$. Uniqueness still follows from \cite[Theorem~1.4]{keum}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{factor}]
Given an algebraic isometry $g:X\rightsquigarrow Y$, realize its image $g\lat(X)$ inside $\lat(Y)_\Q$ by Theorem~\ref{exist}, say by a map $a:Z\rightsquigarrow Y$. Then $a^{-1}g:X\rightsquigarrow Z$ is an integral algebraic isometry. It can be made polarizable by sign and root reflections by \cite[Lemma~6.2]{yang}. In fact the two Picard lattices are identified integrally, by the divisibility test in Section~\ref{pointed} in both directions. Send an ample class to a big and nef one as there. It is perpendicular to no root, since each root on $X$ is effective up to sign by Riemann--Roch. Any perpendicular irreducible curve would be a root by the Hodge index theorem and adjunction. Thus the image is ample. Apply Theorem~\ref{tor}. The corrections and the resulting isomorphism are derived. Necessity of the condition on the low lattice was proved in Section~\ref{pointed}. The exponent is unique by Lemma~\ref{chainlemma}. Applying the result also to the transpose gives either order of the two types of maps.
\end{proof}

For odd $p$ the same argument with the known supersingular Torelli theorem \cite[Theorem~6.5]{yang}, \cite[Corollary~5.1.8]{bl} shows that every supersingular algebraic isometry is represented by a derived isogeny. There is no Frobenius exponent invariant in that case.

\section{Descending a geometric isogeny}\label{descent}

Let $X$ now be of finite height over a perfect field $k_0$ with algebraic closure $k$ and absolute Galois group $G$. No triviality of the action on geometric divisors is assumed. We work with isometries in the sense of this paper, so descent of a map means realization over $k_0$ by a rational correspondence with the specified geometric actions. This does not prescribe the rational equivalence class of the correspondence.

For a lattice $H$ of Theorem~\ref{exist} in the cohomology of $X_k$ put
\[
               N_H=\{v\in\NS(X_k)_\Q:c_1(v)\in H\}.
\]
This is the full divisor lattice for any marking with image $H$, by the primitivity argument of Section~\ref{pointed}. In $N_H\otimes\R$ remove from the positive cone all hyperplanes orthogonal to vectors of square $-2$. Call the connected components chambers, using both sheets of the cone.

\begin{theorem}\label{descend}
Suppose $H$ is $G$-stable. Marked realizations of $H$ over $k_0$, up to isomorphism respecting the cohomological marking, correspond bijectively to $G$-stable chambers. The chamber is the image of the geometric ample cone. In particular a realization exists if and only if
\[
              (N_H^G)^\perp\cap N_H
                  \quad\text{contains no vector of square }-2 .
\]
For a specified geometric marking, its own chamber must be stable. If stable, the form with this marking is unique up to unique compatible isomorphism.
\end{theorem}

\begin{proof}
Over $k$, Theorem~\ref{exist} gives one marking. All chambers are obtained by sign and reflections in roots \cite[Lemma~6.2 and proof of Theorem~6.5]{yang}. Indeed a rational point in any chamber can be brought into the ample cone by the degree argument of Sections~\ref{pointed} and~\ref{spread}, including at two. The whole chamber then lies in that cone since the signs of the intersections with irreducible negative curves are constant on it. Every root is effective up to sign by Riemann--Roch. Two markings $f_i$ with the same image lattice and chamber differ by the integral polarizable isometry $f_2^{-1}f_1$. Theorem~\ref{tor} supplies a unique isomorphism inducing it.

For a stable chamber, the conjugates of a marking therefore give unique transition isomorphisms satisfying the cocycle condition. This is continuous descent. Indeed take a finite Galois extension defining the surface and a representative cycle. Over its absolute Galois subgroup the chosen geometric isomorphisms are the tautological ones. For the finitely many remaining cosets the isomorphisms are defined over the same extension by uniqueness, and projective descent is effective, using the tensor product of the conjugates of an ample line bundle. Average the cycle by corestriction divided by the extension degree. Its cohomological actions are unchanged. The reverse correspondence is obtained by transposition. Conversely, a descended marking clearly gives a stable chamber.

The action on $N_H$ factors through a finite group. A stable chamber contains an invariant positive rational point by convexity and averaging. Conversely the fixed space contains a positive rational vector from an ample class of $X$. If no root is orthogonal to the whole fixed space, perturb within that space to avoid the root hyperplanes. They are locally finite on the positive cone, since the orthogonal complements of positive vectors in a compact neighborhood are uniformly negative definite. This proves the criterion.
\end{proof}

\paragraph{Comparison with earlier descent statements.}
Yang \cite[Lemma~3.9]{ynew} treats certain prime-to-$p$ derived isogenies in odd characteristic assuming that all geometric line bundles on $X$ descend. This hypothesis fixes every chamber. The earlier note \cite[Theorems~1.3 and~2.10]{yold} uses lattice stability alone. Here we read the target in Theorem~1.3 rationally, as in Theorem~2.5 there. With an integral target an isometric embedding of the unimodular lattice would already be onto. Theorem~2.10 makes the descent assertion for a given geometric map. Yang explains on pp.~2--3 of \cite{ynew} that his new manuscript is intended to supersede the earlier note. In transporting descent as in that proof, the application of \cite[Theorem~2.8]{yold} needs polarizability. The distinction matters even at a single tame place, as we show below. The statements about that earlier note refer specifically to the indicated arXiv version. The example does not contradict the later lemma.

\begin{proposition}\label{five}
Let $E/\F_5$ have equation $y^2=x^3+2x$ and put $X=\operatorname{Km}(E\times E)$. There is a Frobenius-stable lattice in $H^2_{\et}(X_k,\Q_2(1))$ isometric to the original lattice and realized by a geometric derived $2$-isogeny, which is not isometric as a Frobenius lattice to $H^2_{\et}(Y_k,\Z_2(1))$ for any K3 surface $Y/\F_5$.
\end{proposition}

\begin{proof}
Here $k=\overline{\F}_5$. Write $L=H^2_{\et}(X_k,\Z_2(1))$ and $S$ for geometric Frobenius on twisted cohomology. We have $\#E(\F_5)=2$ and $E[2]$ consists of two rational points and a conjugate pair $b,b'$. On the sixteen exceptional curves, indexed by $E[2]\times E[2]$, Frobenius fixes four and interchanges six pairs. Therefore
\begin{equation}\label{kumpoly}
              \det(t-S)=(t-1)^{14}(t+1)^6(t^2-\tfrac65t+1).
\end{equation}
Indeed in degree two of the abelian surface the eigenvalues after twist are four ones and the two squares of the elliptic roots of $t^2-4t+5$ divided by five. The Kummer calculation follows by blowing up the sixteen points and taking invariants with rational coefficients \cite[Chapter~1]{huy}. Inversion is trivial on second cohomology. The surface is ordinary by \eqref{kumpoly} and \cite{km}.

Let $\delta_i$, $1\le i\le6$, be the differences within the six pairs of exceptional curves. They have Gram matrix $-4I_6$. Order and orient the first two differences using the pairs $(b,O),(b',O)$ and $(O,b),(O,b')$, respectively. For $x=\delta_1+\delta_2$ set
\[
                   H_2=\{v\in L:(v,x)\in 2\Z_2\}+\Z_2 x/2 .
\]
The vector $x$ is primitive in $L$. Otherwise $x/2$ would be an integral divisor by the Kummer sequence, since the geometric divisor lattice is saturated at two. But it has square $-2$ and is negated by $S$, impossible by Riemann--Roch and invariance of the effective cone. By Lemma~\ref{move} the lattice $H_2$ is isometric to $L$. It is stable since $Sx=-x$. In fact let $C$ be the strict transform of the image of $\{b\}\times E$ and $L_0$ the fibre of the second projection to $E/\{\pm1\}$. Then $C$ is a smooth rational section and $u=C+L_0$ is isotropic with $(x,u)=1$, by the exceptional intersections on the blowup. The vector $w=x+2u$ has square $-4$. The reflection $s_w$ preserves $\{v\in L:(v,x)\in2\Z_2\}$ and sends $u$ to $2u+x/2$. It realizes $H_2$, leaving the other lattices unchanged. This is a geometric derived $2$-isogeny in \cite[Definition~2.3(b)]{yold}, with identity equivalence on the transcendental part. Already $x/2$ prevents descent with all those lattices prescribed. We show why changing the other lattices cannot help.

The negative eigenspace lattice $H_2^{S=-1}$ has determinant of $2$-adic valuation at most six. To see this, start with the six differences. Each projection $X\to E/\{\pm1\}$ gives a further integral half-combination. Indeed over $b$ the fibre is twice the strict transform of the quotient elliptic fibre plus the four exceptional curves indexed by that coordinate. This follows on the blown-up product from the double cover of the base ramified at $b$ and the multiplicity two of the pullback of an exceptional curve under the quotient. Subtract the corresponding fibre over $b'$ and divide the difference of the exceptional sums by two. This gives an integral divisor negated by $S$. Each such anti-invariant pairs evenly with $x$, since pairing with a difference of a conjugate pair doubles an integer.

Modulo the lattice of differences, the two halves have supports of size four on the six pairs, intersecting in two pairs. Their sum modulo this lattice also has support four. Thus $x/2$ with support two gives a third independent half. The index is at least eight, proving the determinant bound since $4^6/8^2=64$.

Suppose $Y$ exists. By Tate for divisors over $\F_{25}$ \cite{iik}, its geometric Picard group has rank twenty, with $S^2=1$ on it. Indeed the two remaining eigenvalues in \eqref{kumpoly} have nonzero $5$-adic valuations. Put $D=\NS(Y_k)^{S=-1}$, negative definite of rank six since an ample class is invariant. At two, saturation identifies $D\otimes\Z_2$ with $H_2^{S=-1}$. At every odd prime $r\ne5$ the anti-invariant lattice is unimodular. The factor $t+1$ is coprime over $\Z_r$ to the other factors of \eqref{kumpoly}, as the quadratic takes value $16/5$ at $-1$. The same characteristic polynomial holds at $r$ \cite{km}, and the resulting orthogonal summand of the unimodular lattice is exactly $D\otimes\Z_r$, by saturation and rank. At five, $Y$ is ordinary and its normalized middle lattice has rank twenty. Its fixed $\Z_5$-lattice for $\varphi$ is unimodular and equals $\NS(Y_k)\otimes\Z_5$ by rank and the mod-five injection in Section~\ref{pointed}. The involution on this Picard lattice therefore also splits off $D\otimes\Z_5$ unimodularly.

Consequently $|\det D|\le64$. With the sign reversed, this even lattice must have a vector of square two. Here is the short packing argument of Blichfeldt \cite{bli}. Otherwise distances between distinct points are at least two. At any point $v\in\R^6$ the sum over lattice points $w$ of $\max(2-|v-w|^2,0)$ is at most two. Indeed for the $j>0$ contributing points the sum of squared distances to $v$ is at least the sum of pairwise squared distances divided by $j$, hence at least $2(j-1)$. Integrating on a fundamental domain gives
\[
       2\sqrt{|\det D|}\ \ge\
       \int_{|u|<\sqrt{2}}(2-|u|^2)\,du
                    =2\pi^3/3>16 ,
\]
a contradiction. The resulting root negated by Frobenius on $Y$ is impossible as on $X$.
\end{proof}

Even for the original lattices there is a simpler illustration for a specified map. Reflect in one of the two exceptional curves of a conjugate pair on $X_k$. This is a derived $\ell$-isogeny for any $\ell\ne5$ \cite[Remark~2.4]{yold}. It preserves the original integral lattice at every place. Conjugating $S$ by this reflection sends one effective exceptional class to the negative of the other, so the marking does not descend.

\paragraph{An odd-place example without eigenvalue $-1$.}
The failure for a single lattice is not special to involutions. In this example the twisted Frobenius $S$ has determinant one and the invariants of $S$ and $S^2$ agree.

Take $E:y^2=x^3+x$ over $\F_5$, now with four rational points, all $2$-torsion. Take the abelian surface that over $\F_{125}$ is the kernel of addition on $E^3$, with descent given by a cyclic permutation of the three coordinates. Equivalently it is the kernel of the trace from the restriction of scalars of $E_{\F_{125}}$. Let $X$ be its Kummer surface. Frobenius has one fixed point and five triples on the $2$-torsion, since a fixed triple must have all coordinates equal with sum zero. On the first cohomology of the abelian surface the four eigenvalues are the products of $1\pm 2i$ with the two primitive cube roots of unity. Exterior square, twist and the exceptional curves give
\[
                 \det(t-S)=(t-1)^8(t^2+t+1)^6(t^2+\tfrac65t+1).
\]

The lattice killed by $1+S+S^2$ contains six orthogonal rank-two blocks with Gram matrix
$\left(\begin{smallmatrix}-4&2\\2&-4\end{smallmatrix}\right)$.
Take successive differences in each of the five exceptional triples. For the last block take differences of the elliptic curves given by setting one coordinate to zero. On the abelian surface they have self-intersection zero and meet pairwise once. Pull back to the blowup and push to $X$ under the double cover. These classes are orthogonal to the exceptional curves and their pairings are multiplied by two by the projection formula.

In three different exceptional triples use cyclic labels $D_{j0},D_{j1},D_{j2}$, and set
\[
               x=\sum_{j=1}^3 (D_{j0}+D_{j1}-2D_{j2}).
\]
It is primitive at $3$ by pairing with $D_{10}$ and has square $-36$. Apply Lemma~\ref{move} at $3$. All six blocks pair with $x$ in $3\Z$, and $(Sx-x)/3$ belongs to their sum. The new lattice is stable and the part killed by $1+S+S^2$ contains all six blocks and also $x/3$, which enlarges their sum by index at least three. Its determinant valuation at $3$ is at most $6-2=4$.

For any K3 surface over $\F_5$ realizing this $3$-adic Frobenius lattice, Tate over $\F_{125}$ gives geometric Picard rank twenty with $S^3=1$ on divisors. The integral kernel of $1+S+S^2$ there has rank twelve. Its determinant is a power of three. Indeed the resultants of $t^2+t+1$ with $t-1$ and $t^2+\tfrac65t+1$ are $3$ and $1/25$ respectively. At five use the same ordinary argument as before and split off the kernel with the projector $1-(1+S+S^2)/3$. Thus the absolute determinant is at most $81$. This negative lattice is perpendicular to an invariant ample divisor and contains no roots. But the packing argument in dimension twelve gives covolume at least $64\pi^6/5040>9$ for the sign-reversed lattice, a contradiction.

\paragraph{Compactness with fixed divisor action.}
The absence of unrestricted lattice descent does not obstruct the compactness argument on the transcendental part. We give the precise variant here. Compare \cite[Theorem~3.7]{yold} and especially \cite[Lemma~5.1]{ynew}. Let $k_0$ be finite and $\ell\ne p$. Let $I$ be the group of $\Q_\ell$-points of the Frobenius centralizer in $\operatorname{SO}(T_\ell(X_k))$. Let $A\subset I$ consist of actions of algebraic self-isometries over $k_0$ whose geometric realizations are compositions of derived $\ell$-isogenies in the sense of \cite[Definition~2.3]{yold}. Then $A$ is discrete and $A\backslash I$ is compact, in every characteristic, without extending $k_0$ to trivialize the action on divisors.

Indeed for $g\in I$ extend by the identity on geometric divisors, use the image lattice at $\ell$ and leave the others unchanged. Now $N_H=\NS(X_k)$, with its original Galois action. Choose the original ample chamber and a fixed primitive ample class over $k_0$ in it for the geometric marking. Here one can start with any ample bundle over $k_0$ and take its primitive root, which descends since $\Br(k_0)=0$. Section~\ref{moves} and Theorem~\ref{descend} give a marked $Y_g$ over $k_0$ with this class ample of the same degree. Only $\ell$-primary twists and chamber adjustments were used. For the convention of \cite[Definition~2.1]{yold}, when a Brauer class is zero its Kummer lift can differ from an integral lift by a rational divisor, which has no effect on the transcendental action. There are only finitely many such polarized surfaces over $k_0$. Indeed the finite-height locus lies in the smooth part of the finite-type polarized moduli stack and admits a finite \'etale level cover by an algebraic space \cite[Corollary~6.18]{br}, \cite[\S5.1 and Proposition~5.1]{iik}. A bounded extension suffices to lift any given point to this cover, and there are only finitely many forms of each polarized surface over a finite field by finiteness of its polarized automorphism group.

If two surfaces are isomorphic over $k_0$, composing through the isomorphism gives a self-map taking one image lattice onto the other. Its transcendental action belongs to $A$. Indeed any isometry commuting with Frobenius there has determinant one since the eigenvalues occur in reciprocal pairs with neither $1$ nor $-1$ by Tate. Intersect the two lattices with $T_\ell$ to see that the elements of $I$ lie in the same double coset modulo $A$ on the left and the compact open stabilizer of the original transcendental lattice on the right. This proves finiteness of the double quotient.

For discreteness, any $a\in A$ acts integrally on the transcendental intersection lattices at all places other than $\ell$. In fact for a primitive transform the twists have $\ell$-power order. At those other places the mixed component calculation of Section~\ref{small} uses only unit denominators and applies in both directions. The transcendental space is the orthogonal of the algebraic Mukai space and is preserved by the rational kernels. Thus the separately chosen divisor action does not affect this integrality. By traces of powers of the projected correspondence the characteristic polynomial on the transcendental part is rational and independent of realization. Its coefficients lie in $\Z[1/\ell]$ and are integral near the identity at $\ell$. They are bounded at infinity by positivity as in Corollary~\ref{single}. Hence only finitely many such polynomials occur near the identity. On a smaller neighborhood we obtain only $(t-1)^{\dim T_\ell}$, forcing the identity by Proposition~\ref{division}. Thus $A$ is discrete and closed. The quotient is Hausdorff and is covered by finitely many images of translates of the compact open stabilizer, proving compactness.

\section{The field of lifting for one automorphism}\label{auto}

We first prove the part of Theorem~\ref{lift} concerning one automorphism. No finiteness of its action on the Picard group is assumed.

\begin{lemma}\label{necessary}
On a complex projective K3 surface the image of the automorphism group on the transcendental lattice is cyclic and finite. For each element every eigenvalue there has the same order as its scalar on the holomorphic two-form. Consequently if a subgroup on $X$ lifts, its special transcendental image is cyclic with the same order as the group of generic scalars on two-forms. This conclusion holds without a Picard-preserving assumption.
\end{lemma}

\begin{proof}
The first assertion follows from \cite[Chapter~3, \S3]{huy}. Indeed integral Hodge isometries preserve the positive two-plane and its negative definite orthogonal complement, giving finiteness by compactness and discreteness. By simplicity of the rational transcendental Hodge structure the cyclotomic factor belonging to the two-form is the only factor of the minimal polynomial. Thus the scalar action is faithful and restriction to any nonzero invariant subspace after extension of scalars remains faithful.

For a lift, specialize divisor classes and use smooth proper base change at $\ell$. The special transcendental space is a nonzero invariant subspace of the geometric generic one. The latter has the complex property just proved, by descent of any finite set of data to a field embeddable in $\C$. Here the geometric Picard group is unchanged by algebraically closed extensions. The order of each scalar is bounded in terms of the rank, since its cyclotomic degree is at most $22$. Thus even for an infinite group its scalar image is finite cyclic and the kernels on this image and on the special transcendental space coincide.
\end{proof}

\paragraph{Preliminary lift over $\barf$.}
For $\gamma\in\Aut(X)$ let $\beta=\gamma^*|_{T}$ be the corresponding element of $D_X$. It is unitary. Choose a stable maximal subfield containing it as in Section~\ref{int}. On the associated CM lift use multiplication by $\beta$ on the transcendental part and $\gamma^*$ on divisors. This is a rational Hodge isometry giving the correct special action. The integrality argument of Proposition~\ref{prescribed} applies on this single lift. Thus $\gamma$ lifts by Torelli and extension, and its transcendental action has finite order $n$ by Lemma~\ref{necessary}. All eigenvalues on this part are primitive $n$-th roots. In particular $\Q[\beta]$ is cyclotomic.

\begin{lemma}\label{root}
Over $\barf$ the automorphism $\gamma$ lifts with integral Picard preservation over
$R=W[\zeta_{p^a}]$, where $p^a$ is the $p$-part of $n$.
\end{lemma}

\begin{proof}
Apply \cite[Theorem~3.4(3)]{iiks} again, now just to the primitive isometry acting by $\beta$ on the transcendental part and trivially on primitive divisors. Denote the resulting rational element of $I^{\rm KS}$ by $\eta$. Its $n$-th power is a scalar. Its action $\rho(\eta)$ on the formal group in the isogeny category, given by \cite[Lemma~8.3]{iik}, therefore has order $d$ dividing $n$, since the action on the vector representation is by conjugation. As the endomorphism algebra of the special formal group up to isogeny is a division algebra, $L_1=\Q_p[\rho(\eta)]$ is a cyclotomic local field generated by a primitive $d$-th root. Its ring of integers acts on $G_0$. Indeed geometric endomorphisms of $G_0$ form the maximal order. The generator is already defined over a finite field as a quasi-endomorphism. Since it is integral geometrically, it descends there as an endomorphism by Galois invariance and torsion-freeness. The ring of integers is generated over $\Z_p$ by this root of unity.

Use the formal-module construction in the proof of \cite[Lemma~9.6]{iik} with $L_1$ itself. Explicitly the action on the tangent line specifies the residue map of $\OO_{L_1}$. Choose an embedding inducing this map into the integers of $W(\F_q)[1/p](\zeta_{p^a})$, enlarging $\F_q$ as needed. Such an embedding exists since the prime-to-$p$ roots of unity are unramified. The universal formal $\OO_{L_1}$-module law is defined over a polynomial algebra over $\OO_{L_1}$. Lift its parameters for the given special formal module to obtain $G$ with $\rho(\eta)$ lifted. One need not lift the whole maximal torus used in the preliminary step. This is where the smaller ramification enters.

Apply the construction of Lemma~\ref{splitgeneric} to $G$. We detail why the resulting K3 surface carries the required Hodge action. The quasi-endomorphism $\eta$ of the special fibre of the Kuga--Satake abelian scheme preserves the lifted filtration. Indeed the line $\Fil(G)$ of \cite[\S7.1]{iik} is stable by construction. The filtration on the dual spin space is specified by the image of Clifford multiplication by a generator of this line, so is stable as well. Therefore $\eta$ lifts as a rational endomorphism, by the same filtered endomorphism argument as in \cite[proof of Theorem~9.7]{iik}. Explicitly, clear denominators and pull back the Poincar\'e bundle on the product of the special abelian variety and its dual by this multiple on the first factor. Its first class belongs to $\Fil^1$ by compatibility with the dual pairing and preservation of filtration. By \cite[Theorem~4.24]{mapo} some positive power lifts. Rigidifying along the two zero sections and using duality gives a lifted multiple of the endomorphism.

Under Betti comparison its conjugation preserves the enlarged vector space, the pairing and the auxiliary marking. These assertions hold on a tame realization by smooth proper comparison with $\eta$, hence on the rational Betti space. The vector embedding into spin endomorphisms is a Hodge embedding. This gives a rational Hodge isometry on the primitive part with the prescribed tame action, exactly as in \cite[Theorem~3.4(2)]{iiks}. The argument uses stability of the filtration by this one element. It does not need the CM conclusion of \cite[Theorem~9.7]{iik}.

Extend by the identity on the polarization. By Corollary~\ref{pic}, the result fixes all divisors rationally. Replace its divisor action by that of $\gamma^*$, retaining the transcendental action. The resulting Hodge isometry is algebraic \cite{bus}. Its specialization agrees with $\gamma^*$ on tame cohomology, hence also on the special crystal by \cite[Corollary~2.2]{iiks} applied to the square. It is integral away from $p$ and on $U^0$ as in Proposition~\ref{prescribed}. On $U^+$ the action is that on $(T_pG)^\vee$ of the lifted $\rho(\eta)$, with the contravariant convention of \cite[Lemma~8.3]{iik}. Indeed under the comparison inside the spin endomorphisms it is the action on the positive summand of \eqref{vec} given by conjugation by $\eta$. On the special Dieudonn\'e module this is the defining action of $\rho(\eta)$, by \cite[Proposition~7.7(4)]{iik}. The lifted action on $G$ has the same rational comparison, so equality follows by full faithfulness. The change on divisors above has no effect on the outer slopes. This proves integrality on $U^+$, and duality handles $U^-$. Torelli, extension and descent as at the end of Section~\ref{prescribe} give the asserted lift over $R$.
\end{proof}

\section{Descent of the lifting criterion}\label{any}

We give the passage to arbitrary $k$, keeping the ramification unchanged. For a positive integer $a$ put $R_a(k)=W(k)[\zeta_{p^a}]$, with $R_0(k)=W(k)$.

\begin{lemma}\label{green}
Let $Z$ be of finite type over $\Z_{(p)}$, and let a family of special points of $Z$ be given by a morphism $S\to Z_{\F_p}$ for $S$ integral of finite type over a finite field. Suppose every geometric closed point lifts to $Z$ over $R_a(\barf)$. Then the geometric generic point, taken in $k$, lifts over $R_a(k)$.
\end{lemma}

\begin{proof}
Restrict to an affine neighborhood of the generic image and shrink $S$ accordingly. For each $r$ the condition of lifting a specified point through $R_a(-)/p^r$ is constructible. Indeed, in a basis over the truncated Witt vectors, use the cyclotomic polynomial of $\zeta_{p^a}$, or the trivial extension if $a=0$. The addition and multiplication laws, the defining equations of $Z$ and reduction to the given point are polynomial conditions in finitely many Witt coordinates. Project the solution scheme. A constructible subset containing all closed points is the whole base. Thus there are solutions over $k$ to every order with the given residue. Apply Greenberg's approximation theorem \cite[Corollary~1]{grn} over the complete discrete valuation ring $R_a(k)$, asking for agreement modulo its maximal ideal. No compatibility among the chosen truncated solutions is required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lift}, parts (1) and (2)]
For one $\gamma$ spread $X$, a basis of its Picard group, an ample class and the graph of $\gamma$ over a smooth integral base of finite type over a finite field. Shrink so that the fibres have finite height and the graph gives an automorphism. At any closed fibre the special transcendental space is an invariant subspace of the transported generic one. Its orthogonal complement there consists of the extra divisor classes perpendicular to the generic Picard space. The latter complement is negative definite over $\Q$ by the Hodge index theorem. Its integral orthogonal group is finite. Thus even the preliminary finite-field lift and Lemma~\ref{necessary} give finite order $n$ on the generic transcendental space, with order dividing $n$ at each closed point. Corollary~\ref{single} gives equality.

We may apply Lemma~\ref{green} to finite-type parameters for this data. Here are details. Replace the finite list of marked line bundles by very ample ones generating the same group, using one sufficiently ample bundle and its products with the basis classes. Take sufficiently large twists to make higher cohomology vanish, and choose bases of sections. Use the resulting embedding into a product of projective spaces, with the coordinates spanning the complete systems. The surface and the graph lie in Hilbert schemes for the fixed polynomials of the family. Use the open conditions of smoothness of the surface and isomorphism for both projections of the graph. One can also require the triviality of the canonical bundle using the K3 open in the smooth proper family. Indeed at a K3 fibre $h^1(\OO)=0$ and duality and Euler characteristic give $h^0(\omega)=1$ nearby, with the evaluation map an isomorphism by properness after shrinking. We thus obtain a finite-type parameter scheme and a morphism after shrinking $S$.

At each closed point Lemma~\ref{root} lifts the automorphism and all the marked classes over $R_a(\barf)$, since the local order divides $n$. The sections lift by cohomology and base change and give a lift of the specified point. Lemma~\ref{green} now gives the desired model over $R_a(k)$. It preserves the whole geometric Picard group since the marked classes generate and specialization is injective. Lemma~\ref{necessary} shows that any field of lifting contains the asserted root of unity, by its action on the rank-one space of two-forms.

We have proved the assertion for one automorphism. The characteristic polynomial of its transcendental action is a power of the $n$-th cyclotomic polynomial by this Picard-preserving lift and the complex argument of Lemma~\ref{necessary}. The same polynomial occurs on the rational crystalline transcendental part. Indeed the traces of all powers on full second cohomology are the intersection numbers of the graphs with the diagonal minus two in both theories, and the divisor contribution is the same. Restricting to the positive slope gives a primitive $n$-th root action on a simple isocrystal of dimension $h$. The action has no nontrivial unipotent part there, since an element satisfying a power of a square-free polynomial in a division algebra satisfies the polynomial itself. The field it generates in the endomorphism division algebra has degree $\phi(p^a)\ord_m(p)$ over $\Q_p$. This degree divides $h$ by the double centralizer theorem, proving \eqref{div}.

For the whole group the kernel on $T_\ell$ is thus independent of $\ell$ and equals the kernel on the positive isocrystal. The image is finite. Indeed it is a torsion subgroup of the automorphism group of a $\Z_\ell$-lattice, and reduction modulo $\ell^2$ has torsion-free kernel by the convergent matrix logarithm. If abelian, the image lies in the multiplicative group of a commutative subfield of the positive division algebra and is cyclic. Necessity for simultaneous lifting follows from Lemma~\ref{necessary}.

Take an element inducing a generator of the cyclic image, and use its Picard-preserving lift. It suffices to show that an element $\delta$ acting trivially on $T_\ell$ lifts to this very model. In fact it lifts to any model over a finite extension of $W$ preserving the integral geometric Picard group. First take the single-element lift already proved for $\delta$. On the complex generic surface $\delta^*-1$ on degree two acts trivially on the transcendental part and is given by a rational linear combination of products of two divisors from a basis of the Picard group. Its coefficients in this basis are integers. Indeed the full Betti lattice is unimodular and the Picard lattice is primitive therein by the integral $(1,1)$ theorem. Thus the tensor square of the Picard lattice is saturated in the full tensor square, which identifies with integral endomorphisms.

Use exactly this integral tensor on the new model, adding back the identity. It acts by the prescribed isometry on divisors and as the identity on the transcendental space. Hence it is an integral Hodge isometry. For fields too large to embed in $\C$, descend the generic surface, marked line bundles and tensor to a finitely generated field in characteristic zero and use complex Torelli there. The polarized isomorphism scheme is of finite type with zero-dimensional fibres, so the map exists over the geometric generic field. A matching pair of ample classes is supplied by any special ample class and its transform. These classes lift to actual line bundles by the section argument of Corollary~\ref{pic}. Extension and descent as in Section~\ref{prescribe} give the required lift of $\delta$, using faithfulness on the special fibre to identify it. Lifts on a fixed model are unique by tame cohomology and generic Torelli. Thus they satisfy all group relations, even if the group is infinite.
\end{proof}

\begin{corollary}\label{wild}
The action on the special two-form factors through the finite transcendental image. Its kernel there is a normal Sylow $p$-subgroup. A necessary condition for failure of simultaneous lifting is $(p-1)\mid h$.
\end{corollary}
\begin{proof}
Apply the single-element lift to each automorphism. Its scalar on the integral rank-one module of two-forms has order $n$ on the generic fibre and order exactly the prime-to-$p$ part of $n$ on reduction. This proves the factorization and identifies the kernel with the set of $p$-elements. The quotient is cyclic of order prime to $p$. For a nontrivial kernel apply \eqref{div} to an element of order $p$ in the image.
\end{proof}

Since $h\le10$, this proves the positive assertion of Theorem~\ref{lift}(3) and the upper bound on ramification. We next show sharpness. A test based only on the action on the special two-form would miss the kernel in Corollary~\ref{wild}.

\section{Sharp bounds for simultaneous lifting}\label{sharp}

For a finite-height surface write $\Gamma$ for the image of $\Aut(X)$ on $T_\ell(X)$, and $b(X)$ for the least index of a subgroup lifting simultaneously. Theorem~\ref{lift}(1) identifies $b(X)$ with the least index of a cyclic subgroup of $\Gamma$.

\begin{theorem}\label{index}
The following are sharp bounds. In the third column we consider only noncyclic images. Each row is attained by the action of a finite group on a single surface of the indicated height.
\[
\begin{array}{ccccc}
p& \max b(X)&\max|\Gamma| &\text{image}&h\\ \hline
2 &4&168 &(Q_8\rtimes C_3)\times C_7&6\\
3 &2&132 &C_3\rtimes C_{44}&10\\
5 &4&160 &C_5\rtimes C_{32}&8\\
7 &6&252 &C_7\rtimes C_{36}&6\\
11&2&44 &C_{11}\rtimes C_4&10
\end{array}
\]
In all characteristics a cyclic image has order at most $66$. If $h$ is odd, the entire group lifts over $W$. For any given subgroup of $\Aut(X)$, the optimal uniform index bounds for finding a subgroup that lifts are
\[
\begin{array}{lcc}
 & \text{over a finite extension of }W &\text{over } W\\ \hline
\text{any subgroup}&6&11\\
\text{normal subgroup}&12&42.
\end{array}
\]
These bounds are unchanged by requiring integral preservation of the Picard group.
\end{theorem}

We first give the upper bounds. The lower bounds and the remaining assertions of Theorem~\ref{lift} follow in Section~\ref{examples}.

\paragraph{Two restrictions on orders.}
Every element of order $n=p^a m$ in $\Gamma$, with $p\nmid m$, satisfies
\begin{equation}\label{phi}
   \phi(n)\mid 22-\rk\NS(X),\qquad \phi(p^a)\ord_m(p)\mid h .
\end{equation}
These follow from the single cyclotomic factor and \eqref{div}. In particular $\phi(n)\le20$ and $n\le66$. The latter check is finite since $n\le2\phi(n)^2$, as seen on prime powers with the factor two used only at two. The short enumerations below can also be checked by the ancillary script.

\paragraph{The wild subgroup.}
By Corollary~\ref{wild} we have $\Gamma=P\rtimes\langle c\rangle$ with $P$ a normal Sylow $p$-subgroup and $c$ of order $m$ prime to $p$. Indeed lift a generator of the quotient and take a power of order $m$ still generating the quotient. All abelian subgroups are cyclic. In particular if $P$ is nontrivial it has a unique subgroup of order $p$, by taking a central subgroup of this order.

We will use the action of $\Gamma$ on the formal Brauer group. The special positive isocrystal comes from the contravariant Dieudonn\'e module of this formal group, as in Lemma~\ref{splitgeneric}. Thus the kernel on it is the kernel on the formal group, by Dieudonn\'e theory and torsion-freeness of the endomorphism ring. Use inverse pullbacks if needed for the action convention. For $u\in P$ of order $p$, in the endomorphism ring
\[
                         \prod_{i=1}^{p-1}(1-u^i)=[p]
\]
by the cyclotomic identity in the division algebra. All factors have the same initial degree in a local coordinate, since $1+\cdots+u^{i-1}$ has nonzero derivative for $1\le i<p$. Formal and ordinary differences have the same initial degree by factoring out the equation of the diagonal. Composition multiplies degrees. Thus $u(z)=z+A z^s+\cdots$ with $s=p^{h/(p-1)}$ and $A\ne0$. If $cuc^{-1}=u^j$ and $\lambda=c'(0)$, then
\begin{equation}\label{jet}
                       j=\lambda^{1-s}\quad\text{in }k .
\end{equation}
Indeed compare the two compositions in degree $s$. The derivative has order $m$ since a nonidentity series of finite prime-to-$p$ order cannot be tangent to the identity, by the first nonlinear term.

We include an elementary proof that $P$ is cyclic or $Q_8$. Suppose it is noncyclic. Take $x$ of maximum order $p^a$. Its centralizer in $P$ is $\langle x\rangle$ since all abelian subgroups are cyclic. Its normalizer is larger by the normalizer condition for $p$-groups. Take $y$ representing an element of order $p$ in the normalizer modulo $\langle x\rangle$. Write $yxy^{-1}=x^r$ and $y^p=x^b$. Then $r$ has order $p$ modulo $p^a$, so $a\ge2$, and $(r-1)b=0$ modulo $p^a$. For every $i$,
\[
                  (x^iy)^p=x^{b+i(1+r+\cdots+r^{p-1})}\ne1
\]
by uniqueness of the subgroup of order $p$. For $p$ odd one has $r=1+jp^{a-1}$ with $p\nmid j$. Hence $p\mid b$ and the sum is $p$ modulo $p^a$, giving a contradiction. For $p=2$ and $a\ge3$ the possibilities $1+2^{a-1}$ and $-1+2^{a-1}$ give the same contradiction. In the first case $2\mid b$ and $\gcd(1+r,2^a)=2$. In the second $2^{a-1}\mid b$ and $1+r=2^{a-1}$. Thus $r=-1$, also the only possibility for $a=2$, and $b=2^{a-1}$ modulo $2^a$.

If $a\ge3$ replace $x$ by a power of order eight. Now $y$ has order four and $[y,x]=x^{-2}$ has order four as well. Every order-four element $v$ has first nonlinear degree $2^{h/2}$ since $v^2=-1$ and $(1-v)(1-v^3)=[2]$. But series tangent to the identity of first nonlinear degrees $s,t$ commute modulo $z^{s+t-1}$, as follows by expanding their compositions. Taking $t=2^{h/2}$ for $y$ gives a contradiction. Hence $a=2$. The quotient of $P$ by its unique involution has exponent two, so is abelian. Thus $\langle x\rangle$ is normal, and $P/\langle x\rangle$ embeds into $\Aut(C_4)$, proving $P=Q_8$.

\paragraph{Odd characteristic.}
If $P=C_{p^a}$ is nontrivial, write $d$ for the order of the conjugation action of $c$ on $P$ and $k_0=m/d$. Then $d$ divides both $m$ and $p-1$, and $P\times\langle c^d\rangle$ is a normal cyclic subgroup of order $p^a k_0$ and index $d$. Each prime $r\mid d$ divides $k_0$. Otherwise $c^{m/r}$ acts nontrivially on $P$, so permutes the primitive $P$-character spaces over $\overline\Q_\ell$ in cycles of length $r$. Summing the translates of a nonzero vector from one such space gives a nonzero fixed vector, impossible by the single cyclotomic factor for $c^{m/r}$.

Apply \eqref{phi} to $m$ and $p^a k_0$.
\begin{itemize}
\item At $11$ one has $a=1$, $k_0\mid10$ and $\phi(k_0)\le2$, so $k_0\le2$. Thus $5\nmid d$, $d\le2$ and $m\le4$.
\item At $7$ one has $a=1$, $k_0\mid6$ and $d\le6$, giving $m\le36$.
\item At $5$ one has $a=1$, $\ord_{k_0}(5)\le2$, $\phi(k_0)\le5$ and $d\mid4$. Thus $k_0\mid24$ and $k_0\le12$. The only possibility above $m=32$ is $k_0=12$ and $d=4$. An element of order $60$ forces $h=8$. Then $s=25$ in \eqref{jet} and $\lambda^{-24}$ has order two since $m=48$. This contradicts $d=4$.
\item At $3$ one has $d\le2$. If $a=2$, then $k_0\mid2$ and $m\le4$. If $a=1$, then $m\le44$. Indeed the only prime-to-three integer above $44$ with totient at most $20$ is $50$, and $\ord_{50}(3)=20$.
\end{itemize}
These give the odd rows. Over $W$ the complement has index $|P|\le11$. Its central subgroup $\langle c^d\rangle$ has index $|P|d$, at most $22,42,20,18$ respectively in the preceding cases.

\paragraph{Characteristic two.}
A cyclic $P$ is centralized by its odd complement since $\Aut(P)$ is a $2$-group. It has order at most $16$ by \eqref{phi}. Thus $\Gamma$ is cyclic and its subgroup with wild part of order at most two has index at most eight and lifts over $W$.

Suppose $P=Q_8$. Then $Z(P)\times\langle c\rangle$ has index four and lifts over $W$. Since $\Aut(Q_8)$ has order $24$, $c^3$ centralizes $P$. This gives a central cyclic subgroup $Z(P)\times\langle c^3\rangle$ of index at most twelve, also lifting over $W$. The only odd $m>21$ with $\phi(m)\le20$ are $25,27,33$. The first two violate \eqref{phi}. For $33$ the element $c^3$ together with an order-four element gives an element of order $44$, impossible since $2\ord_{11}(2)=20$. Thus $|\Gamma|\le168$.

The odd-height assertion follows from \eqref{phi} as well. At odd $p$ no order-$p$ element can occur, and at two no order-four element can occur. In all the upper bounds we take the preimage in $\Aut(X)$, then intersect with the given subgroup. This preserves normality when required and cannot increase index.

\section{Examples attaining the bounds}\label{examples}

We use the special surfaces of Matsumoto \cite[Example~7.3, Table~1]{matord} at $2,3,5,7$, with enlarged groups, and Sch\"utt's example at $11$ \cite[(3), (4) and Corollary~3.2]{sch}. We give details to verify the full images. Write $C_r$ for a cyclic group of order $r$. All birational actions extend to the smooth minimal K3 models by minimality.

For $2,3,5,7$ finite height follows already from the order $m$ of the scalar on two-forms of a tame generator below. On a supersingular K3 surface this order divides $p^\sigma+1$ for the Artin invariant $\sigma$ by Nygaard's result as used in \cite[Lemma~2.1 and Remark~2.2]{matord}, including the argument there for $p=2$. No positive power of the indicated prime is $-1$ modulo $7,11,4,3$ respectively, divisors of the corresponding $m$. At $11$ we use the height-ten calculation of Sch\"utt.

In each odd case the indicated translation acts nontrivially on the transcendental space. Indeed its quotient is rational by eliminating the Artin--Schreier expression. For the quotient map to a smooth rational model, compose the graph with its transpose. On a dense open this gives the sum of the translation graphs, using a finite \'etale torsor. Terms supported over proper closed subsets on either side act trivially between transcendental parts, by the divisor description of degree-two classes supported in positive codimension and duality. As the graph factors the action through a rational surface, the translation invariants on the transcendental space vanish. The same argument applies at two to the central involution. Together with the faithful tame scalar this proves injection into $\Gamma$. Indeed a kernel must lie in the wild subgroup, and every nontrivial subgroup of $Q_8$ contains its central involution.

\paragraph{At two.}
Use the elliptic surface
\[
                           y^2+y=x^3+t^7.
\]
With $s=1/t$, $X=s^4x$ and $Y=s^6y$ the equation at infinity is $Y^2+s^6Y=X^3+s^5$. In the completed local ring set $s'=s(1+sY)^{1/5}$. This gives the $E_8^0$ rational double point $Y^2=X^3+(s')^5$ of \cite[Table~1]{mard}. The rest of the Weierstrass surface is smooth. The fundamental line bundle is $\OO(2)$, giving a K3 after resolution by the elliptic surface formulas \cite[\S\S4, 6 and 12]{ss}. Over $k$ the eight maps
\[
             (x,y)\longmapsto(x+r,y+r^2x+v),\qquad
             r\in\F_4,\quad v^2+v=r^3
\]
form $Q_8$. They are closed under composition and all with $r\ne0$ square to $y\mapsto y+1$. The order-three scaling of $x$ rotates the three pairs of noncentral elements. Adjoin also the independent order-seven scaling of $t$. The product of the two scalings acts on $dt\wedge dx$ with order $21$. Thus $6\mid h$ by \eqref{phi}, giving $h=6$. The group has order $168$ and its largest cyclic subgroup has order $42$. Indeed an element projecting nontrivially to $C_3$ has cube central in $Q_8\rtimes C_3$, since its cube lies in $Q_8$ and the induced action fixes no nonzero class modulo the centre.

\paragraph{At three.}
Use $y^2=x^3-x+t^{11}$. The affine surface is smooth and at infinity the same change of coordinates gives $Y^2=X^3-s^8X+s$, smooth also at the cusp. Again the fundamental line bundle is $\OO(2)$. Translation in $x$ by one is normalized by the map
\[
                     (t,x,y)\longmapsto(\lambda t,b^2x,b^3y)
\]
for primitive roots $\lambda,b$ of orders $22,4$ respectively. Indeed $\lambda^{11}=b^6=-1$. The scalar on $dt\wedge dx/y$ is $\lambda/b$, of order $44$. The group is $C_3\rtimes C_{44}$ by inversion, and $\ord_{44}(3)=10$ gives $h=10$.

\paragraph{At five.}
Take the double plane
\[
                     z^2=x_0(y^5-yx^4+x_0^4x)
\]
of \cite[Example~9.5]{keum}. The branch quintic is smooth and the line cuts it transversely in five points. The double plane has five nodes. Its minimal resolution is K3 by adjunction and the direct image of the structure sheaf to the plane. On $x=1$ take $y\mapsto y+1$ and the scaling
\[
                   (x_0,y,z)\longmapsto(b^2x_0,b^8y,b^5z)
\]
for $b$ of order $32$. The scalar on $dx_0\wedge dy/z$ is $b^5$ of order $32$, and conjugation acts on the translations by $b^8$ of order four. Now $\ord_{32}(5)=8$ gives $h=8$.

\paragraph{At seven and eleven.}
Take respectively
\[
          y^2=x^3+t^7-t,\qquad y^2=x^3+x+t^{11}-t .
\]
See \cite[Example~8.6(1)]{keum} and \cite[(3), (4)]{sch}. The total space is smooth on the finite chart by the $t$ derivative. In the degree-two trivialization at infinity the constant coefficients have orders $5,1$ respectively, so the Weierstrass equations are minimal with fundamental line bundle $\OO(2)$. Translation $t\mapsto t+1$ is normalized by the map
\[
                      (t,x,y)\longmapsto(b^6t,b^2x,b^3y)
\]
with $b$ of order $36,4$ respectively. The scalar on $dt\wedge dx/y$ is $b^5$ of the same order as $b$. The actions on the wild subgroups have orders six and two. At seven $\ord_{36}(7)=6$ gives $h=6$. More generally Wang and Zheng \cite[Proposition~3.1]{wz} obtain this height for any finite-height K3 with a symplectic automorphism of order seven. At eleven the translation requires ramification ten.

\paragraph{The lower bounds.}
Each image just constructed has the upper-bound order for a noncyclic group, hence is the full image. In each odd case every element outside the centralizer of the translations is conjugate to an element of the tame complement by a translation. Hence the largest order is $\max(m,pm/d)=pm/d$, proving the index bounds. In particular we need index six at seven. Over $W$ the order-eleven translation forces index at least eleven. At seven a normal tame subgroup centralizes $P$ since its commutators with $P$ lie in the intersection, so has index at least $42$.

At two a normal cyclic subgroup intersects $Q_8$ in at most the centre since the complement rotates the three order-four subgroups. Its commutators with $Q_8$ are therefore central, so it acts trivially on $Q_8/Z(Q_8)$. Its image in the tame quotient has order at most seven, and the subgroup itself has order at most fourteen. This gives the lower bound twelve even allowing ramification. All these lower bounds apply to the displayed finite groups themselves. This proves Theorems~\ref{lift} and~\ref{index}.

\paragraph{Examples in height two.}
Take the Kummer K3 surface of $E_s\times E_o$, where the subscripts denote supersingular and ordinary elliptic curves. Over the respective prime fields use
\[
\begin{array}{c|cc}
 p&E_s&E_o\\ \hline
 2&y^2+y=x^3&y^2+xy=x^3+1\\
 3&y^2=x^3-x&y^2=x^3+x^2+1 .
\end{array}
\]
The traces are $(0,-1)$ and $(0,-2)$, respectively. For the almost ordinary Kummer surface at two use \cite[\S4.2 and Corollary~4.5]{ls}, lifting the smooth cubics to $\Z_2$ if necessary. At three use the usual Kummer construction \cite{huy}. In both cases the tensor $H^1(E_s)\otimes H^1(E_o)$ is the full transcendental space before twist. Indeed the other eighteen classes are divisor classes and these four eigenvalues have slopes $1/2,3/2$, by the quotient calculation and \cite{km}. Thus the height is two. The tensor identification is equivariant under automorphisms of $E_s$ fixing the origin, by pullback on the open quotient and projection away from the exceptional curves.

In characteristic two take $\omega\in\F_4$ of order three. For $a=1,\omega$ the maps
\[
                 (x,y)\longmapsto(x+a,y+a^2x+\omega)
\]
are automorphisms of $E_s$. Their commutator is $(x,y)\mapsto(x,y+1)$, inversion. In characteristic three take $x\mapsto x+1$ fixing $y$, and $(x,y)\mapsto(-x,iy)$ with $i^2=-1$. The latter conjugates the former to its inverse. In both cases the finite group acts noncommutatively on the tensor by faithfulness on the first factor. This prevents simultaneous lifting. For the full automorphism group of the characteristic-two example see Kond\=o and Mukai \cite[Theorem~6.1]{konmu} and the discussion in \cite[Remark~6.3]{vla}.

\section{Wild orders on the transcendental part}\label{orders}

Write $n$ for the order on $T_\ell$ of a single automorphism, and $m$ for its order on the special two-form. Corollaries~\ref{single} and~\ref{wild} give just one cyclotomic factor $\Phi_{mp^a}$, with $n=mp^a$. This also determines the order of the scalar on the generic two-form of every lift, by Lemma~\ref{necessary}. We now address the list in \cite[Example~7.3]{matord} at finite height.

\begin{theorem}\label{orderlist}
For finite-order automorphisms of finite-height K3 surfaces the possible nontrivial $p$-parts of $n$ are precisely
\[
                      2,\ 4,\ 8,\ 3,\ 9,\ 5,\ 7,\ 11 .
\]
Without the finite-order hypothesis the only further candidate is $16$.
\end{theorem}

By \eqref{div} and $h\le10$ the eight displayed values and $16$ exhaust the possibilities. The cases $2,4,3,5,7,11$ occur in \cite[Example~7.3]{matord} and Section~\ref{examples}. We give finite-order examples for $8$ and $9$ and rule out $16$ for finite-order automorphisms. The issue here is the order on the transcendental part. For instance, translations by sections of order eight already occur on a supersingular K3 in characteristic two \cite[Theorem~7.1]{il}.

\paragraph{Two elliptic surfaces.}
Over the prime fields take the affine equations
\begin{align}
   y^2+y &= B(t,x)
      =x^3+(t^3+t^2)x^2+(t^4+t^3+t^2+t+1)x+t^5+t^2
                    &&(p=2),\label{eight}\\
   y^2 &= x^3-x-t^7+t^5 &&(p=3).\label{nine}
\end{align}
Use the Weierstrass compactifications with fundamental bundle $\OO(2)$. Both are smooth on the given chart and along the section. For $s=1/t$, $X=s^4x$ and $Y=s^6y$ the respective equations are
\begin{align*}
 Y^2+s^6Y &=X^3+(s+s^2)X^2+(s^4+s^5+s^6+s^7+s^8)X+s^7+s^{10},\\
 Y^2 &=X^3-s^8X-s^5+s^7.
\end{align*}
In each case the only singularity is at the origin. At three the change $s'=s(1-s^2+s^3X)^{1/5}$ in the completion gives the $E_8^0$ singularity \cite[Table~1]{mard}.

At two we describe the resolution. Blow up three times, each time at the origin of the current $s$-chart. In the $i$-th chart substitute $X=s^iU,\ Y=s^iV$ in the original equation and divide by $s^{2i}$. We obtain
\[
 V^2+sP_i(U)+O(s^2)=0,\qquad
 P_1=U^2(U+1),\quad P_2=U^2,\quad P_3=U^2+U+1.
\]
The new reduced exceptional is a line. The singular points on this chart are over roots of $P_i$ on that line. Simple roots give ordinary double points since the quadratic tangent cone $V^2+c s(U-U_0)+d s^2$, $c\ne0$, defines a smooth conic. The double root, when present, gives the next centre. For the direction missed by the $s$-chart write $s=U_{\rm old}w,\ V_{\rm old}=U_{\rm old}z$ in the preceding chart, starting with $X,Y$ in place of $U_{\rm old},V_{\rm old}$. Divide by $U_{\rm old}^2$. At step one the equation starts $z^2+X(1+w)+O(X^2)=0$, smooth at the origin. At steps two and three the missed point is a node with tangent cone $z^2+U_{\rm old}w$. Blowing up each of the five nodes resolves the surface. Two of these insert a conic between successive exceptional lines. The others attach one leaf to the first and two to the third. The original cuspidal cubic has smooth strict transform meeting the first line at the point $w=z=0$, since there it has $w=0$, $X=z^2$. This gives the extended $D_8$ tree in the fibre.

Both resolutions are K3 surfaces. Indeed the Weierstrass models are anticanonical in the projective bundle of lines in $\OO\oplus\OO(4)\oplus\OO(6)$ over $\PP^1$, with equation of class $\OO_{\PP}(3)\otimes\pi^*\OO(12)$ for the bundle projection $\pi$. At two each ambient point blowup has surface multiplicity two, preserving the anticanonical property. Adjunction and the structure sheaf sequence give trivial canonical bundle and $H^1(\OO)=0$, since $H^1(\OO)$ of the threefold vanishes. At three the same calculation on the Weierstrass model suffices by rationality and crepancy of the singularity. The fibre is of type $\mathrm{II}^*$ by the elliptic fibre classification \cite[\S4.1 and Figure~4]{ss}. Thus in both cases the reduced boundary of the affine equation is a tree of rational curves consisting of the section and the fibre at infinity.

\paragraph{Two cyclic covers.}
The respective generators $g$ are
\[
\begin{array}{ll}
 (t,x,y)\longmapsto(t+1,x+t,y+tx)       & (p=2),\\
 (t,x,y)\longmapsto(t+1,x+t(t+1),y)    & (p=3).
\end{array}
\]
At two the change in $B$ is $t^2x^2+tx$. The square adds $1$ to $x$ and $x+t^2+t$ to $y$, fixing $t$. The fourth power adds $1$ to $y$ alone. At three the change in $-t^7+t^5$ is $f-f^3$ for $f=t(t+1)$ and the cube of $g$ subtracts one from $x$ alone. Thus these are automorphisms of orders eight and nine on the smooth models. On the affine opens the quotient maps are
\[
\begin{array}{ll}
 (t,x,y)\longmapsto(u,v)=(t^2+t,x^2+x+tu),\quad u=t^2+t & (p=2),\\
 (t,x,y)\longmapsto(u,y)=(t^3-t,y) & (p=3).
\end{array}
\]
Indeed the coordinates are invariant and the maps are finite \'etale torsors by the successive Artin--Schreier equations and the indicated powers of $g$.

For a primitive eighth or ninth root $\zeta$, respectively, project onto the character taking $g$ to $\zeta$. Use Grothendieck's trace formula \cite[(1.12)]{del} for the rank-one summand of the finite \'etale pushforward on the affine plane. Its alternating compactly supported trace is the sum of $\zeta^j$ over rational points of the plane, up to inverting $\zeta$ throughout, where $g^j$ gives the arithmetic Frobenius permutation on the fibre. We use untwisted degree two. The proper $H^0,H^4$ give no contribution and the boundary has only constants and classes with Frobenius eigenvalues $p$ times roots of unity. Thus the projected trace on proper $H^2$ differs from the sum by terms of valuation at least one. Here we embed the field of the eigenvalues and character values into $\overline\Q_p$, giving $p$ valuation one, and use \cite{km} for the full Frobenius polynomial.

At two reduce $B$ by $t^2=t+u,\ x^2=x+tu+v$. This gives
\[
                 B=(ut+v)x+u+v+uvt .
\]
The power $g^{u+2v}$ agrees with Frobenius on $t,x$ and adds $(ut+v)x+uv+uvt$ to $y$. Hence for $(u,v)=(0,0),(0,1),(1,0),(1,1)$ the exponents are $0,6,5,7$. The sum is
\[
                     1-\zeta-\zeta^2-\zeta^3=2\zeta/(\zeta-1)
\]
of valuation $3/4$.

At three take $u=0,1,-1$. We have $t^3=t+u$ and $x^3=x+y^2+ut^4$. For $u=1,-1$ respectively, $ut^4=f(t),-f(t-1)$. The exponent is therefore $u-3y^2$, with $y^2=0$ or $1$. The sum is
\[
                 (1+\zeta+\zeta^{-1})(1+2\zeta^{-3}).
\]
The first factor has valuation $1/2-1/6=1/3$ and the second has square $-3$, giving total valuation $5/6$.

Each primitive character space is Frobenius stable and thus supplies at least one eigenvalue of valuation below one. These eigenvalues lie on the transcendental part, so the orders there are eight and nine. The slope list implies finite height and $h\ge4,6$ respectively by counting the characters. The trace valuations give $1-1/h\le3/4,5/6$ respectively, hence $h=4,6$.

In the first example $\Gamma=C_8$. Indeed $P$ is cyclic by Section~\ref{sharp} and \eqref{div} now forces $|P|=8$ and $m=1$ for the tame complement. In the second, $c:(t,x,y)\mapsto(-t,-x,iy)$, $i^2=-1$, conjugates $g$ to $g^{-1}$ and acts on $dt\wedge dx/y$ with order four. Thus we obtain $C_9\rtimes C_4$ on the transcendental part. It is the full image by the bound $m\le4$ when $|P|=9$ in Section~\ref{sharp}.

\paragraph{Excluding sixteen for finite-order automorphisms.}
Suppose the $2$-part is $16$ in characteristic two. By \eqref{phi} the height is eight and $\rk\NS=6$. Indeed the transcendental dimension is divisible by eight and lies between $16$ and $21$. For a finite-order automorphism take a power of $2$-power order retaining the order $16$ on the transcendental part. Its order on the Picard lattice is at most eight, since $\phi(16)>6$. By faithfulness on $H^2_{\et}$ at one prime different from two \cite[Theorem~1.4]{keum}, its geometric order is exactly sixteen.

The eighth power is then an involution acting by $-1$ on the entire transcendental part. Its graph meets the diagonal with intersection number at most $2+6-16<0$. Its fixed locus must contain a curve, since isolated intersections contribute positive lengths. The quotient by the involution is rational by \cite[Theorem~3.7]{dk}. The induced action of the cyclic quotient of order eight is faithful by Galois theory of function fields. This contradicts \cite[Theorem~1]{dolg}, which excludes elements of order eight in the plane Cremona group in characteristic two. This proves Theorem~\ref{orderlist}. The possibility of transcendental order sixteen for an infinite-order automorphism remains open here.

\paragraph{Research disclosure.}
This paper was prepared primarily by OpenAI Codex (GPT-6). Separate AI agents contributed arguments and checked the proofs. The ancillary program \texttt{anc/checks.py} checks finite calculations in the examples and the order bounds using Python 3 and its standard library. No human checking or understanding of any part is claimed. The work has not been externally peer reviewed or formally verified.

\end{document}